\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{bm}
\usepackage{amsmath,amssymb,mathtools,mathrsfs}
\usepackage{booktabs,array,microtype}
\usepackage[a4paper,left=29mm,right=29mm,top=30mm,bottom=30mm,headheight=14pt]{geometry}
\usepackage{enumitem,graphicx,longtable,tabularx}
\usepackage[dvipsnames]{xcolor}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,
 bookmarksnumbered=true,bookmarksdepth=2,pdflang={en},
 pdfauthor={Santiago Pineda Montoya}]{hyperref}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}
\DeclareMathSizes{8.5}{8}{6}{5}
\allowdisplaybreaks[2]
\setlist{nosep,leftmargin=6mm}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\N}{\mathbb N}
\newcommand{\PP}{\mathbf P}
\newcommand{\E}{\mathbb E}
\newcommand{\one}{\mathbf 1}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\Frob}{\operatorname{Frob}}
\newcommand{\sfcount}{\pi^{\mathrm{sf}}_E}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}

\theoremstyle{definition}

\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{mainthm}{Theorem}

\hypersetup{pdftitle={Squarefree Frobenius traces in the family of integral j-invariants}}
\newcommand{\step}[2]{\par\smallskip\noindent\textit{Step #1. #2.}\enspace\ignorespaces}
\newcommand{\sref}[1]{\hyperref[#1]{\S\ref*{#1}}}
\newcommand{\TV}{d_{\mathrm{TV}}}
\newcommand{\rgl}{\rho_{\mathrm{gl}}}
\newcommand{\JJ}{\mathcal J(J)}
\newcommand{\Grp}{\mathcal G}
\newcommand{\disc}{\mathfrak d}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\eps}{\varepsilon}
\newcommand{\zeron}{\mathbb N_0}
\newcommand{\lgl}{\mathscr L}
\newcommand{\avej}{\mathbb E_{\mathcal J}}
\newcommand{\ps}{\mathfrak s}
\newcommand{\Da}{\mathcal D}
\newcommand{\expo}[1]{\mathrm e\!\left(#1\right)}
\newcommand{\testlaw}[2]{\langle #1,#2\rangle}
\newcommand{\ms}[1]{\left\|#1\right\|_{2,\mathcal J}}
\begin{document}
\title[Frobenius traces and integral $j$-invariants]{Squarefree Frobenius traces in the family\\ of integral $j$-invariants}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Universidad Nacional de Colombia, Medell\'in, Colombia}
\email{sapinedamo@unal.edu.co}
\date{December 13, 2026}

\begin{abstract}
For an elliptic curve over the rationals without complex multiplication
(non-CM), the trace case of the squarefree-value conjecture of Akhtari,
David, Hahn and Thompson predicts the density of primes with
squarefree Frobenius trace. We prove this case unconditionally in
mean square over a family. For each non-CM integral $j$-invariant
with $|j|\le J$ we take one explicit curve. As the prime bound $x$
tends to infinity and $J/x$ tends to infinity at any rate, the
proportion of primes with squarefree trace approaches the individual
curve's predicted density in mean square.
We also determine the distribution of the largest positive integer
whose square divides a nonzero trace, with mean-square convergence
in total variation and mean convergence of moments of order between
zero and one. The mean distance between the individual predicted
laws and the law for the full matrix group is $J^{-1/2+o(1)}$.
For curves whose adelic Galois image has index two we compute the
distance exactly.
The proof determines the order of the large sieve constant for prime
denominators up to $Q$ and lengths $Q\le N\le Q^{2-\varepsilon}$
for every fixed $0<\varepsilon<1$. When
$N=\lfloor Q^{1+\eta}\rfloor$ with $0<\eta<1$ fixed, the lower
bound shows that the factor $\log\log Q$ in Henryk Iwaniec's
question is necessary for unrestricted coefficients.
\end{abstract}
\maketitle
\markboth{S. PINEDA MONTOYA}{FROBENIUS TRACES AND INTEGRAL $j$-INVARIANTS}
\tableofcontents
\enlargethispage{3pt}

\setlength{\abovedisplayskip}{8pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{8pt plus 2pt minus 2pt}
\section{Introduction}\label{sec:intro}
For an elliptic curve $E$ over the rationals $\Q$, let $j(E)$
denote its $j$-invariant. We say that $E$ is non-CM if its
endomorphism ring over an algebraic closure $\overline{\Q}$ is $\Z$,
so $E$ has no complex multiplication. A prime $p$ is of good
reduction if a minimal integral Weierstrass model at $p$ has nonsingular
reduction. In that case the reduction is an elliptic curve $\widetilde E$ over the field $\F_p$ of $p$ elements. Its
Frobenius trace is $a_p(E)=p+1-\#\widetilde E(\F_p)$. A nonzero
integer is squarefree if no prime square divides it. Both signs,
including $\pm1$, enter the count. For a real prime bound $x\ge3$
let $\pi(x)$ count the primes up to $x$ and put
\[
 \sfcount(x)=\#\{p\le x:p\text{ good for }E,\ a_p(E)\ne0,\
                    |a_p(E)|\text{ squarefree}\}.
\]
Akhtari, David, Hahn and Thompson \cite[Conjecture~2.2]{ADHT}
predict an asymptotic for squarefree values of $f(a_p(E),p)$ for
squarefree polynomials $f\in\Z[X,Y]$ in their setting.
For $f(X,Y)=X$ the question is whether the proportion
$\sfcount(x)/\pi(x)$ tends to the density prescribed by the Galois
image of $E$.
Let $J\ge x$ be a bound on the absolute value of an integer
$j$-invariant. We prove the prediction in mean square for one curve per non-CM
integral invariant $|j|\le J$, unconditionally as $x\to\infty$
and $J/x\to\infty$.

We compare each curve to its own density before averaging the
squared errors. This prevents cancellation between curves.

Two features make this range possible. A quadratic twist of a model
$Y^2=X^3+aX+b$ is a curve with coefficients $(t^2a,t^3b)$ for
some nonzero $t$ in the base field. The two curves become
isomorphic after adjoining $\sqrt t$. Over $\Q$, twisting preserves
the absolute trace at primes of good reduction for both curves.
Consequently a single parameter modulo $p$ suffices to count square
divisors. A large sieve estimate for prime denominators then controls
the fluctuations of these counts over integral parameters. Its
dependence on the ratio of length to denominator bound allows even
$J=x\log\log\log x$ for sufficiently large $x$. A separate comparison
of Galois images recovers the individual densities. This argument
does not establish the asymptotic for any prescribed curve.

We specify first the parameter average, the prime sample on each
curve and the matrix model for its predicted probabilities.
All logarithms are natural. The letters $p$ and $\ell$ denote
primes, $(a,b)$ in a coprimality condition denotes the greatest
common divisor, and $\one_A$ is the indicator of $A$. The notation $O(Y)$ means a quantity of absolute value at most a constant times $Y$, and $u\sim v$ means $u/v\to1$. The symbols
$\ll,\gg$ denote inequalities up to a positive factor, and
$\asymp$ denotes both inequalities. Subscripts record dependence
of the constants. Write $\varphi$ for Euler's
totient, $\mu$ for the M\"obius function, $\tau(n)$ for the number
of positive divisors of $n$, and $v_\ell$ for the $\ell$-adic valuation with $v_\ell(\ell)=1$ and
$v_\ell(0)=+\infty$.

\subsection{The family and the probability spaces}
For the family, define
\begin{equation}\label{eq:model}
 k_j=\frac{j}{1728-j},\qquad
 E_j:\quad Y^2=X^3+3k_j X+2k_j
 \qquad(j\in\Z\setminus\{0,1728\}).
\end{equation}
For the short equation $Y^2=X^3+aX+b$, the discriminant is
$-16(4a^3+27b^2)$ and the $j$-invariant is
$1728\cdot4a^3/(4a^3+27b^2)$. Substituting $a=3k_j$, $b=2k_j$
gives discriminant $-1728 k_j^2(k_j+1)$, nonzero for the indicated
parameters, and invariant $1728k_j/(k_j+1)=j$. Let
\[
 \JJ=\{j\in\Z:|j|\le J,\ j\ne0,1728,\ E_j\text{ is non-CM}\}.
\]
There are thirteen rational CM invariants, including $0,1728$,
and $1$ is outside that list \cite[Table~3]{BCM}. Thus $\JJ$ is
nonempty throughout our range and $|\JJ|=2\lfloor J\rfloor+O(1)$.
For a function $Z$ of $j$ write
\[
 \avej Z=\frac{1}{|\JJ|}\sum_{j\in\JJ}Z(j),\qquad
 \ms{Z}=(\avej |Z|^2)^{1/2}.
\]
Thus inequalities for $\ms{Z}$ bound the root mean square.

Let $\N=\{1,2,\ldots\}$ and $\zeron=\N\cup\{0\}$. For $t\in\Z\setminus\{0\}$ let
\[
 D(t)=\max\{d\in\N:d^2\mid t\}
     =\prod_{\ell}\ell^{\lfloor v_\ell(t)/2\rfloor}.
\]
Indeed $d^2\mid t$ exactly when $2v_\ell(d)\le v_\ell(t)$ at each
prime. Sample a prime uniformly from
$p\le x$. If $p$ is good and $a_p(E_j)\ne0$, record $D(a_p(E_j))$.
Otherwise record the symbol $0$. Denote the resulting probability
law on $\zeron$ by $P_{j,x}$. For any probability law $\lambda$
on this countable space we write $\lambda(d)=\lambda(\{d\})$ and
$\lambda(S)=\sum_{d\in S}\lambda(d)$ for $S\subseteq\zeron$. Thus $P_{j,x}(1)=\pi^{\rm sf}_{E_j}(x)/\pi(x)$.
The convention at zero keeps the sample size the same on every curve.

For a commutative ring $R$ write $\GL_2(R)$ for the group
of invertible two by two matrices and $\SL_2(R)$ for its
subgroup of determinant one. We write $\tr$ for the trace and
$\det$ for the determinant. Put $\widehat\Z=\prod_\ell\Z_\ell$,
where $\Z_\ell$ is the ring of $\ell$-adic integers, and set
$\Grp=\GL_2(\widehat\Z)$.
For $m\ge1$ let $E[m]$ be the subgroup of $E(\overline{\Q})$ killed
by multiplication by $m$. Choosing compatible bases on these
subgroups gives an action of $\operatorname{Gal}(\overline{\Q}/\Q)$ on
the torsion, with image $\Gamma_E\le\Grp$. A change of bases
conjugates the image and preserves every trace used below.
On each compact group we use Haar probability, the translation
invariant measure of total mass one.
For $g\in\Grp$ write $g_\ell$ for its $\ell$-adic component and put
\[
 D_\Grp(g)=\prod_\ell\ell^{\lfloor v_\ell(\tr g_\ell)/2\rfloor}.
\]
We interpret a vanishing local trace or infinitely many positive
exponents as the value $+\infty$.
This product is finite almost surely, both for Haar probability
on $\Grp$ and for Haar probability on $\Gamma_E$
(see \sref{sec:local}). Write $\rgl$ and $\rho_E$ for the two
laws, extended by zero at $0$, and abbreviate $\rho_{E_j}$ to $\rho_j$.
Set
\[
 \delta_E=\rho_E(1),\qquad
 \delta_{\rm gl}=\rgl(1)=\prod_\ell\left(1-\frac1{\ell^2-1}\right).
\]
We verify in \sref{sec:local} that $\delta_E$ is positive and equals
the constant in \cite[(2.3)]{ADHT} for $f(X,Y)=X$. In this
notation the mean-square assertion is
\[
 \frac1{|\JJ|}\sum_{j\in\JJ}
 \left|\frac{\pi^{\rm sf}_{E_j}(x)}{\pi(x)}-\delta_{E_j}\right|^2
 \longrightarrow 0\qquad (x\to\infty,\ J/x\to\infty).
\]
The event $D=1$ is just one atom of the distribution considered below.

\subsection{Main results}
For probabilities $\lambda,\lambda'$ on $\zeron$ define
\[
 \TV(\lambda,\lambda')=\frac12\sum_{d\ge0}|\lambda(d)-\lambda'(d)|,
 \qquad
 \testlaw{\lambda}{F}=\sum_{d\ge0}\lambda(d)F(d)
\]
for $F\colon\zeron\to\mathbb C$ whenever the second sum converges
absolutely. Total variation equals the supremum of
$|\lambda(S)-\lambda'(S)|$ over $S\subseteq\zeron$, attained by
$\{d:\lambda(d)\ge\lambda'(d)\}$ since the signed difference has
total mass zero. For $\theta\ge0$ define the $\theta$-moment of
$\lambda$ to be $\sum_{d\ge1}d^\theta\lambda(d)$ and define the weighted discrepancy
\[
 \Da_\theta(\lambda,\lambda')
 =\sum_{d\ge1} d^\theta|\lambda(d)-\lambda'(d)|.
\]
Since $\lambda(0)-\lambda'(0)=-\sum_{d\ge1}(\lambda(d)-\lambda'(d))$,
we have $\TV\le\Da_0\le2\TV$. To state the rate, put
\begin{equation}\label{eq:scale}
 \lgl(r)=1+\log(1+\log r)\quad(r\ge1),\qquad
 \ps=\ps(x,J)=\sqrt{\frac{x}{J}\,\lgl(J/x)}.
\end{equation}
Since $1\le\lgl(r)\le 1+\log r\le r$, we have $0<\ps\le1$ and $\ps\to0$ if $J/x\to\infty$.

\begin{mainthm}[The family law]\label{thm:A}
For each fixed $A>0$, uniformly for $J\ge x$ and for either
$\lambda_j=\rho_j$ or $\lambda_j=\rgl$,
\begin{align}
 \ms{\TV(P_{j,x},\lambda_j)}
 &\ll_A \ps\log(e/\ps)+(\log x)^{-A},\label{eq:tvmain}\\
 \sup_{|F|\le1}\ms{\testlaw{P_{j,x}}{F}-\testlaw{\lambda_j}{F}}
 &\ll_A \ps+(\log x)^{-A}.\label{eq:testmain}
\end{align}
In \eqref{eq:testmain} the complex-valued test can depend on $x,J$
and is common to all curves in the average. In particular,
\begin{equation}\label{eq:ADHT}
 \ms{\frac{\pi^{\rm sf}_{E_j}(x)}{\pi(x)}-\delta_{E_j}}
 \ll_A \ps+(\log x)^{-A}.
\end{equation}
\end{mainthm}

In \eqref{eq:tvmain} the supremum defining total variation is taken
separately for each curve. The three upper bounds tend to zero as soon as
$x\to\infty$ and $J/x\to\infty$. For $J\ge x^{1+\eps}$ with fixed
$\eps>0$ each error is $O_{A,\eps}((\log x)^{-A})$ for every fixed $A$.
Corollary~\ref{cor:maximal} gives a maximal version of \eqref{eq:tvmain}.
The bounds are unconditional. They use the ineffective
Siegel--Walfisz theorem.

\begin{mainthm}[Weighted laws]\label{thm:B}
For $0<\theta<1$ and fixed $A>0$, uniformly for $J\ge x$ and either choice of
$\lambda_j$ in Theorem~\ref{thm:A},
\begin{equation}\label{eq:weightedmain}
 \avej\Da_\theta(P_{j,x},\lambda_j)
 \ll_{A,\theta} \ps^{1-\theta}+(\log x)^{-A}.
\end{equation}
For $0<\theta<1/2$ the same bound holds with $\ms{\Da_\theta(P_{j,x},\lambda_j)}$
on the left. For $\theta\ge1$ the $\theta$-moment of each
of $\rho_j$ and $\rgl$ is infinite.
\end{mainthm}

The first two theorems allow either target law. To measure the
difference between the targets, let $I_E=[\Grp:\Gamma_E]$ be the
index of the adelic image. A \emph{Serre curve} is an elliptic
curve over $\Q$ with $I_E=2$. For a non-CM $E/\Q$ let $\Delta_E$
be the discriminant of any rational Weierstrass model.
A change of model scales $\Delta_E$ by a rational twelfth power,
so the field $\Q(\sqrt{\Delta_E})$ is intrinsic. Write $\disc_E$
for the discriminant of the ring of integers of this field
(its fundamental discriminant), with $\disc_E=1$ for $\Q$.

\begin{mainthm}[Variation of the adelic law]\label{thm:C}
As $J\to\infty$, for every $\eps>0$,
\begin{equation}\label{eq:adelicmain}
 J^{-1/2}\ll \avej\TV(\rho_j,\rgl)
       \ll_\eps J^{-1/2+\eps}.
\end{equation}
For every Serre curve $E/\Q$,
\begin{equation}\label{eq:exactTV}
 \TV(\rho_E,\rgl)=
 c_2(\disc_E)
 \prod_{\substack{\ell\mid\disc_E\\\ell>2}}\frac{2}{\ell(\ell^2-1)},
 \qquad
 c_2(\disc_E)=
 \begin{cases}
 1/6&v_2(\disc_E)=0,\\
 1/12&v_2(\disc_E)=2,\\
 1/96&v_2(\disc_E)=3.
 \end{cases}
\end{equation}
\end{mainthm}

The signed calculation in Proposition~\ref{prop:serrediscrepancy} also determines the
correction at a single atom. For a Serre curve the squarefree density equals
$\delta_{\rm gl}$ if and only if $8\mid\disc_E$. Even then the
two laws differ. The atom $d=2$
detects the correction through a condition modulo $16$.
The lower bound in \eqref{eq:adelicmain} has a different source.
It comes from $j=1728+n^2$, independently of the Serre curve estimate.

\subsection{The large sieve with prime denominators}
The analytic input that controls the fluctuations over $j$ is a
large sieve inequality. Its constant depends on the number of
coefficients and on the largest prime denominator.
Put $\mathrm e(t)=\exp(2\pi i t)$ for real $t$. For $Q\ge2$ and $N\in\N$ let $\Delta(N,Q)$ be the smallest
constant such that, for every complex sequence $c_1,\ldots,c_N$,
\begin{equation}\label{eq:primeLS}
 \sum_{p\le Q}\sum_{a=1}^{p-1}
   \left|\sum_{n=1}^N c_n\expo{na/p}\right|^2
 \le\Delta(N,Q)\sum_{n=1}^N|c_n|^2.
\end{equation}
The order of
$\Delta$ in the following range accounts for the scale in
\eqref{eq:scale}.

\begin{mainthm}[Prime denominators]\label{thm:D}
For fixed $0<\eps<1$ and $Q\le N\le Q^{2-\eps}$ one has
\begin{equation}\label{eq:sharpLS}
 \Delta(N,Q)\asymp_\eps\frac{Q^2}{\log Q}\,\lgl(N/Q).
\end{equation}
\end{mainthm}

Wolke \cite{Wolke,Wolke2} studied the spacing of fractions with
prime denominators and the resulting large sieve inequalities.
Iwaniec \cite[p.~2338, (1.3)]{Iwa} recalls Wolke's upper bound
\[
 \Delta(N,Q)\ll \frac{Q^2\log\log Q}{\log(Q/\sqrt N)}
 \qquad(N\le Q^2(\log Q)^{-8})
\]
and immediately after (1.3) raises the question of removing
$\log\log Q$ for general coefficients.

\begin{corollary}[Iwaniec's question for unrestricted coefficients]\label{cor:iwaniec}
For each fixed $0<\eta<1$ and $N=\lfloor Q^{1+\eta}\rfloor$,
as $Q\to\infty$,
\[
 \frac{\Delta(N,Q)}{Q^2/\log(Q/\sqrt N)}\asymp_\eta\log\log Q.
\]
\end{corollary}
\begin{proof}
Since $(\log Q)^8=o(Q^{1-\eta})$,
this length is in Wolke's range for all sufficiently large $Q$.
It also lies in the range of Theorem~\ref{thm:D} with
$\eps=(1-\eta)/2$. Now
$\log(Q/\sqrt N)\sim(1-\eta)(\log Q)/2$ and
$\lgl(N/Q)\sim\log\log Q$. Thus \eqref{eq:sharpLS} rules out
the proposed removal for unrestricted coefficients.
\end{proof}

The gain in Iwaniec's Theorem~2 depends on excluding indices
divisible by specified small primes. The lower bound here uses
coefficients of modulus one at every index. Near $N=Q$ the dependence
on $N/Q$ in the upper bound matters, since the parameter $J/x$
in Theorem~\ref{thm:A} can tend to infinity arbitrarily slowly.
The lower bound in Theorem~\ref{thm:D} concerns general exponential
sums and gives no lower bound for the actual error in Theorem~\ref{thm:A}.
The distinction matters because the lower bound is attained in
order of magnitude by phases concentrated near a rational
frequency. The Fourier coefficients from the trace problem are
constrained by the finite-field counts.

\subsection{Relation to earlier work and plan of the proof}
Theorems~2.3 and~2.4 of \cite{ADHT} recall average results of
David and Jim\'enez Urroz for the Frobenius discriminant and of Gekeler
for the order of the reduction. Their Theorem~2.5 averages
the predicted constants for general squarefree polynomials over
boxes of Weierstrass coefficients. Here the family has one parameter,
and we control the mean square error of the prime counts themselves.
At a generic invariant over $\F_p$ the two twists have the same
absolute trace. We can therefore apply Castryck and Hubrechts'
distribution theorem \cite{CH} to congruences at small levels and
Deuring's class number formula to individual traces in the tail.

Jones \cite{Jones} bounded the mean square error in Chebotarev's
theorem for division fields over boxes of Weierstrass coefficients.
The dual of \eqref{eq:primeLS} lets us use a single integral parameter
and sum the discrepancies over countably many trace events.
Jones also studied averages of the Lang--Trotter, Koblitz and
cyclicity constants \cite{JonesAvg}. Here Zywina's specialization
theorem \cite{Zspec} supplies the index-two subfamily. Its defining
character, as in the character-sum method of \cite{Brau}, gives the
correction at each atom of the individual law.

Figure~\ref{fig:family} traces the proof. The local probabilities
in \sref{sec:local} give the target for the finite-field estimate of
\sref{sec:vertical}. The spacing theorem in \sref{sec:sieve} transfers
this estimate to integral parameters in \sref{sec:transfer}.
Section~\ref{sec:adelic} passes from the full matrix law to each
curve's law. Finally, \sref{sec:consequences} gives moment and
maximal estimates. Corollary~\ref{cor:familytail} controls the loss
from a finite sieve in mean square, and Proposition~\ref{prop:fixedsieve}
identifies the loss whose decay is equivalent to the asymptotic on
a prescribed curve.

\begin{figure}[p]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
 box/.style={draw=black!65,rounded corners=1.5pt,fill=black!4,align=center,
    font=\fontsize{8.5}{10.5}\selectfont,text width=4.07cm,inner sep=2.5pt,minimum height=1.07cm},
 inpt/.style={box,fill=black!18},wide/.style={text width=13.97cm},
 dbl/.style={text width=8.96cm},
 frameboxx/.style={draw=black!55,rounded corners=4pt,line width=.5pt},
 titlebox/.style={fill=white,inner sep=2pt,font=\fontsize{9}{10}\selectfont\bfseries},
 arr/.style={-{Stealth[length=1.6mm,width=1.2mm]},line width=.5pt,draw=black!85}]
\draw[frameboxx] (0,0) rectangle (15,-5.36);
\node[titlebox] at (7.5,0) {The finite-field law averaged over primes};
\node[inpt] (a) at (2.55,-1.07) {Absolute trace is invariant\\under quadratic twists};
\node[inpt] (b) at (7.50,-1.07) {Castryck--Hubrechts and\\Siegel--Walfisz};
\node[inpt] (c) at (12.45,-1.07) {Deuring and the bound\\for class numbers};
\node[box] (d) at (2.55,-2.68) {One parameter for each\\generic invariant};
\node[box] (e) at (7.50,-2.68) {Small moduli\\Estimate \eqref{eq:small}};
\node[box] (f) at (12.45,-2.68) {Large squares and zero\\Estimates \eqref{eq:Deuring} and \eqref{eq:tailp}};
\node[box,wide] (g) at (7.5,-4.29) {Weighted inversion, Lemma~\ref{lem:inv}, compares the average with the full matrix law\\Proposition~\ref{prop:vertical} gives an error smaller than any fixed negative power of $\log x$};
\foreach \i/\j in {a/d,b/e,c/f}{\draw[arr] (\i)--(\j);}
\foreach \i in {d,e,f}{\draw[arr] (\i.south)--(\i.south |- g.north);}
\draw[frameboxx] (0,-6.1) rectangle (15,-13.04);
\node[titlebox] at (7.5,-6.1) {Fluctuations over integral parameters};
\node[inpt] (h) at (2.55,-7.15) {Dirichlet approximation\\and Brun--Titchmarsh};
\node[inpt] (i) at (7.5,-7.15) {A crowded residue class\\for a multiple of a primorial};
\node[inpt] (j) at (12.45,-7.15) {Periodic functions of $j$\\at prime moduli};
\node[box] (k) at (2.55,-8.76) {Local spacing \eqref{eq:spacing}\\and the upper bound};
\node[box] (l) at (7.5,-8.76) {An exponential test giving\\the matching lower bound};
\node[box] (m) at (12.45,-8.76) {Fourier inversion\\and duality \eqref{eq:dual}};
\node[box,dbl] (n) at (5.02,-10.37) {Theorem~\ref{thm:D} determines the order of $\Delta(N,Q)$\\Only the upper estimate enters the transfer};
\node[box] (o) at (12.45,-10.37) {Lemma~\ref{lem:transfer}\\Mean square fluctuations};
\node[box,wide] (p) at (7.5,-11.98) {Combine Lemma~\ref{lem:transfer} with Proposition~\ref{prop:vertical} for individual atoms and for their tails\\Theorems~\ref{thm:A} and~\ref{thm:B} with the full matrix law in \sref{sec:transfer}};
\foreach \i/\j in {h/k,i/l,j/m,m/o,n/o}{\draw[arr] (\i)--(\j);}
\foreach \i in {k,l}{\draw[arr] (\i.south)--(\i.south |- n.north);}
\draw[arr] (o.south)--(o.south |- p.north);
\draw[frameboxx] (0,-13.78) rectangle (15,-20.72);
\node[titlebox] at (7.5,-13.78) {From the full matrix law to the individual curve};
\node[inpt] (q) at (2.55,-14.83) {Index two and the\\quadratic character \eqref{eq:character}};
\node[inpt] (r) at (7.5,-14.83) {Specialization and\\the adelic index bound};
\node[inpt] (s) at (12.45,-14.83) {Parameters $j=1728+n^2$\\with square discriminant};
\node[box] (t) at (2.55,-16.44) {Local signed factors\\Lemma~\ref{lem:signed} and \eqref{eq:exactTV}};
\node[box] (u) at (7.5,-16.44) {Upper bounds for the mean\\and the second moment};
\node[box] (v) at (12.45,-16.44) {Lower bound from the\\image modulo two};
\node[box,wide] (w) at (7.5,-18.05) {Theorem~\ref{thm:C} gives mean distance $J^{-1/2+o(1)}$\\Weighted estimates \eqref{eq:meanrho} and \eqref{eq:rmsrho} control the change of law};
\node[box,wide] (x) at (7.5,-19.66) {Apply the triangle inequality to the full matrix estimates\\Theorems~\ref{thm:A} and~\ref{thm:B} with $\rho_j$, including the squarefree prediction \eqref{eq:ADHT}};
\foreach \i/\j in {q/t,r/u,s/v,t/u,w/x}{\draw[arr] (\i)--(\j);}
\foreach \i in {t,u,v}{\draw[arr] (\i.south)--(\i.south |- w.north);}
\end{tikzpicture}
\caption{Proof of the family law. The first two panels control the mean and the fluctuations of the prime statistics. The last panel tracks the variation of the predicted law with the curve.}
\label{fig:family}
\end{figure}
\clearpage

\section{The local laws and inversion}\label{sec:local}

For a probability $\lambda$ on $\zeron$ and $d\ge1$, write
\[
 V_\lambda(d)=\sum_{k\ge1}\lambda(kd).
\]
This is the probability of a positive multiple of $d$. In particular,
$V_\lambda(1)=1-\lambda(0)$. The event corresponding to $V_{\rgl}(d)$
is a trace congruence modulo $d^2$. We first compute the probabilities
of these congruences and then recover the probabilities of individual
values from divisibility data.

\subsection{The full matrix group}
Write $G_m=\GL_2(\Z/m\Z)$ for $m\ge1$, with $G_1$ the trivial group,
and put $\Grp_\ell=\GL_2(\Z_\ell)$.
A group subscript on $\PP$ or $\E$ specifies the Haar measure used.
For $g_\ell\in\Grp_\ell$ write
$K_\ell=\lfloor v_\ell(\tr g_\ell)/2\rfloor$, the exponent of
$\ell$ in the product defining $D_\Grp$. Put
$b_\ell=1-1/(\ell^2-1)$ and $\zeta(2)=\sum_{n\ge1}n^{-2}$.

\begin{lemma}\label{lem:gl}
The variable $D_\Grp$ is finite almost surely on $\Grp$. For $d\ge1$,
\begin{align}
 v(d):=V_{\rgl}(d)
   &=d^{-2}\prod_{\ell\mid d}(1-\ell^{-2})^{-1}
     \le\zeta(2)d^{-2},\label{eq:v}\\
 \rgl(d)&=\frac{\delta_{\rm gl}}{d^2}
                  \prod_{\ell\mid d} b_\ell^{-1}.\label{eq:glatom}
\end{align}
\end{lemma}

\begin{proof}
Among the $\ell^3$ matrices of trace zero over $\F_\ell$, the
singular ones have characteristic polynomial $T^2$, so their square
vanishes. Each nonzero such matrix has rank one, and its image and
kernel are the same line $L$. Conversely, fixing $L$ and an isomorphism
$\F_\ell^2/L\to L$ determines one such matrix. There are $\ell+1$
lines and $\ell-1$ choices of isomorphism for each. Including the
zero matrix gives $1+(\ell+1)(\ell-1)=\ell^2$ singular matrices.
The proportion of trace-zero matrices in $G_\ell$ is therefore
\[
 \frac{\ell^3-\ell^2}{(\ell^2-1)(\ell^2-\ell)}
   =\frac{\ell}{\ell^2-1}.
\]

Reduction from $\Grp_\ell$ to $G_{\ell^a}$ is surjective for
$a\ge1$, since every lift of an invertible matrix has unit
determinant. Its fibers have equal Haar measure. A matrix
modulo $\ell^a$ has $\ell^4$ lifts modulo $\ell^{a+1}$, obtained
from any one lift by adding $\ell^aH$, where $H$ runs through the
two by two matrices over $\F_\ell$. Each possible next digit of
the trace occurs $\ell^3$ times. Starting with the proportion
modulo $\ell$ and specifying $2k-1$ further trace digits gives
\begin{equation}\label{eq:tailgl}
 \PP_{\Grp_\ell}(K_\ell\ge k)
 =\PP_{\Grp_\ell}(\ell^{2k}\mid\tr g_\ell)
 =\frac{\ell^{-2(k-1)}}{\ell^2-1}\qquad(k\ge1).
\end{equation}
Letting $k$ tend to infinity gives $\PP_{\Grp_\ell}(K_\ell=\infty)=0$
at every prime. Since $\sum_\ell\PP_{\Grp_\ell}(K_\ell\ge1)<\infty$,
the first Borel--Cantelli lemma also shows that almost surely only
finitely many exponents are positive. Together these statements
give the asserted finiteness of $D_\Grp$.

Haar probability on $\Grp=\prod_\ell\Grp_\ell$ is the product of
the local Haar probabilities. Thus $v(d)$ is the product of the
tails in \eqref{eq:tailgl} with $k=v_\ell(d)$ over $\ell\mid d$.
This gives \eqref{eq:v}, including the bound by the Euler product
for $\zeta(2)$. Taking consecutive differences in \eqref{eq:tailgl}
gives $\PP_{\Grp_\ell}(K_\ell=k)=\ell^{-2k}$ for $k\ge1$ and
$\PP_{\Grp_\ell}(K_\ell=0)=b_\ell$. The event $D_\Grp=d$ prescribes
$K_\ell=v_\ell(d)$ at every prime. Impose these conditions first
for $\ell\le y$ and let $y\to\infty$. Continuity from above gives
\eqref{eq:glatom}, with $\delta_{\rm gl}=\prod_\ell b_\ell>0$
since $\sum_\ell(1-b_\ell)<\infty$.
\end{proof}

\subsection{Restriction to the Galois image}
For a non-CM curve $E/\Q$, the index $I_E=[\Grp:\Gamma_E]$ controls
the probability of every trace event. Away from the primes dividing
a level of $\Gamma_E$ one can compute the atoms exactly.

\begin{proposition}\label{prop:individual}
Let $E/\Q$ be a non-CM elliptic curve. For $d\ge1$ one has
$\rho_E(d)\le I_E\rgl(d)$ and $V_{\rho_E}(d)\le I_E v(d)$.
There is an integer $M_E\ge1$ such that for $(d,M_E)=1$,
\begin{equation}\label{eq:indatom}
 \rho_E(d)=\frac{\delta_E}{d^2}\prod_{\ell\mid d}b_\ell^{-1}.
\end{equation}
Here $\delta_E>0$ is the constant of \cite[(2.3)]{ADHT} for $f(X,Y)=X$.
For $\theta\ge0$, the moment $\sum_{d\ge1}d^\theta\rho_E(d)$
is finite exactly when $\theta<1$. The same holds for $\rgl$.
\end{proposition}

\begin{proof}
By Serre's open image theorem \cite{Serre}, $\Gamma_E$ is open in
$\Grp$ and contains the kernel of reduction modulo some $M_E$.
Its Haar probability is the restriction of Haar probability on
$\Grp$ multiplied by $I_E$, since its $I_E$ cosets have equal
measure. Applying this to $D_\Grp=d$ and $d\mid D_\Grp$ gives
both bounds. It also gives almost sure finiteness on $\Gamma_E$.

Membership in $\Gamma_E$ is determined modulo $M_E$. Thus,
under Haar probability on $\Gamma_E$, the components at
$\ell\nmid M_E$ retain their independent full-group laws and are
independent of the joint component at $\ell\mid M_E$. Write
$\Gamma_E(m)$ for the reduction of $\Gamma_E$ modulo $m$ and
$\operatorname{rad}(m)=\prod_{\ell\mid m}\ell$. Reduction is
uniform on its finite image. Hence the joint probability that
$K_\ell\ge1$ for all $\ell$ dividing a squarefree integer $d$ is
the proportion of matrices of trace zero in $\Gamma_E(d^2)$.
Applying inclusion-exclusion at the primes dividing $M_E$ and
multiplying by the probability of $K_\ell=0$ at all other primes gives
\begin{equation}\label{eq:adhtconstant}
 \delta_E=
 \left(\sum_{d\mid\operatorname{rad}(M_E)}\mu(d)
 \frac{\#\{g\in\Gamma_E(d^2):\tr g=0\}}{|\Gamma_E(d^2)|}\right)
 \prod_{\ell\nmid M_E} b_\ell .
\end{equation}
For the level used in \cite[(2.3)]{ADHT}, only its squarefree
divisors contribute to their sum, so \eqref{eq:adhtconstant} gives
their constant. The calculation gives $\rho_E(1)$ for every level
whose congruence kernel lies in $\Gamma_E$.

The finite factor in \eqref{eq:adhtconstant} is positive. Indeed,
the identity has trace $2$, and all matrices in $\Gamma_E$ congruent
to it modulo $\operatorname{rad}(M_E)^2$ satisfy $K_\ell=0$ for
$\ell\mid M_E$. This neighborhood has positive Haar measure. The
remaining product is positive by Lemma~\ref{lem:gl}. For
$(d,M_E)=1$, imposing $D_\Grp=d$ changes only the local conditions
at $\ell\mid d$. Each such condition replaces the factor $b_\ell$
by $\ell^{-2v_\ell(d)}$, which proves \eqref{eq:indatom}.

The bounds $\rho_E(d)\le I_E\rgl(d)\le I_E v(d)$ and
\eqref{eq:v} give convergence of both moments for $\theta<1$.
For $\theta\ge1$, \eqref{eq:indatom} gives
$d^\theta\rho_E(d)\ge\delta_E/d$ on the progression
$d\equiv1\pmod{M_E}$. The harmonic series on this progression
diverges. Equation~\eqref{eq:glatom} gives the lower bound
$d^\theta\rgl(d)\ge\delta_{\rm gl}/d$ for every $d$.
\end{proof}

\subsection{Recovering atoms from divisibility probabilities}
To compare the finite-field law with $\rgl$, we need to pass from
congruence counts to a bound for all positive atoms at once. The
following estimate makes explicit the weight incurred by inversion.

\begin{lemma}[Weighted inversion]\label{lem:inv}
Let $\lambda,\lambda'$ be probabilities on $\zeron$.
If $\theta\ge0$ and
$\sum_{d\ge1}d^\theta\tau(d)(V_\lambda(d)+V_{\lambda'}(d))<\infty$,
then
\begin{equation}\label{eq:inversion}
 \Da_\theta(\lambda,\lambda')
 \le\sum_{d\ge1}d^\theta\tau(d)|V_\lambda(d)-V_{\lambda'}(d)|.
\end{equation}
\end{lemma}

\begin{proof}
For fixed $r\ge1$, the hypothesis gives
$\sum_{k,h\ge1}\lambda(rkh)=\sum_{k\ge1}V_\lambda(rk)<\infty$.
We may therefore rearrange the absolutely convergent series
\[
 \sum_{k\ge1}\mu(k)V_\lambda(rk)
 =\sum_{n\ge1}\lambda(rn)\sum_{k\mid n}\mu(k)
 =\lambda(r).
\]
Subtract the corresponding identity for $\lambda'$, take absolute
values and sum over $r$ with weight $r^\theta$. Grouping the
nonnegative terms by $d=rk$ attaches to
$|V_\lambda(d)-V_{\lambda'}(d)|$ the coefficient
$\sum_{r\mid d}r^\theta |\mu(d/r)|\le d^\theta\tau(d)$.
\end{proof}

In \sref{sec:vertical} the small values of $d$ in \eqref{eq:inversion}
will be estimated by counting Frobenius matrices modulo $d^2$.
The terms at larger $d$ will instead be bounded by counting the
possible nonzero integer traces divisible by $d^2$.

\section{The averaged finite-field law}\label{sec:vertical}

Fix a prime $p>3$ and put $U_p=\F_p\setminus\{0,1728\}$. For each
$u\in U_p$, the equation \eqref{eq:model} over $\F_p$ gives a smooth
curve $E_u$ of invariant $u$. We call these invariants generic.
Write $a_p(E)=p+1-\#E(\F_p)$ for the Frobenius trace of a curve
over $\F_p$. On $U_p$ set $D_p(u)=D(a_p(E_u))$ when the trace is
nonzero and $D_p(u)=0$ when it vanishes. Extend $D_p$ by zero to the
two exceptional invariants. For $p=2,3$ set $D_p(u)=0$ for every
$u\in\F_p$.

Let $\nu_p$ denote the law of $D_p(u)$ for uniform $u\in\F_p$.
Sampling first a prime $p\le x$ uniformly and then $u$ gives the law
\[
 \bar\nu_x=\frac1{\pi(x)}\sum_{p\le x}\nu_p.
\]
Throughout, $L=\log x$. To compare $\bar\nu_x$ with $\rgl$, we
estimate the probabilities $V_{\bar\nu_x}(d)$ that the recorded value
is a positive multiple of $d$. For small $d$ these are determined,
up to the contribution of trace zero, by the Frobenius class modulo
$d^2$. For large $d$ we count the individual traces allowed by
Hasse's bound $|a_p(E)|\le2\sqrt p$.

\subsection{Two counts over a finite field}
For $(p,m)=1$, the group of geometric $m$-torsion points of $E$ is
free of rank two over $\Z/m\Z$. In any basis the map raising
coordinates to the $p$th power gives a matrix in $G_m$ with
characteristic polynomial $T^2-a_p(E)T+p$ modulo $m$. Denote its
conjugacy class by $\Frob_{p,m}(E)$.

\begin{lemma}[Frobenius at a fixed determinant]\label{lem:vertical-frobenius}
Let $m\ge4$, $p>3$, and $p\nmid m$. If $C\subseteq G_m$ is a union
of conjugacy classes and $C=-C$, then
\begin{equation}\label{eq:CH}
 \frac1p\#\{u\in U_p:\Frob_{p,m}(E_u)\subseteq C\}
 =
 \frac{\#\{g\in C:\det g\equiv p\pmod m\}}
      {|\SL_2(\Z/m\Z)|}
 +O\!\left(\frac{m^7}{\sqrt p}\right)
\end{equation}
with an absolute implied constant.
\end{lemma}

\begin{proof}
For a conjugacy class $\mathcal C$ of determinant $p\bmod m$,
Castryck and Hubrechts \cite[Theorem~2]{CH} give its frequency among
all $\F_p$-isomorphism classes as
\[
 \frac{|\mathcal C|}{|\SL_2(\Z/m\Z)|}
 +O\!\left(\frac{m^2\log\log m}{\sqrt p}\right).
\]
Here the level is prime to $p$, and the determinant fiber is a coset
of $\SL_2(\Z/m\Z)$. Only classes in this fiber can occur. Summing
over those contained in $C$ costs at most
$O(m^6\log\log m/\sqrt p)$, since their number is at most
$|G_m|\le m^4$.

Each $u\in U_p$ gives two $\F_p$-isomorphism classes. They are
quadratic twists and their Frobenius classes differ by sign
\cite[Lemma~6]{CH}. Thus either both contribute or neither does.
At $0$ and $1728$ the numbers of classes are at most six and four,
respectively \cite[Chap.~X, \S5]{Sil}. If $T$ generic invariants
contribute, the frequency among all isomorphism classes is therefore
\[
 \frac{2T+O(1)}{2(p-2)+O(1)}=\frac{T}{p}+O(p^{-1}).
\]
Combining the two estimates gives \eqref{eq:CH}.
\end{proof}

\begin{lemma}[Individual traces and square divisors]\label{lem:vertical-traces}
For $p>3$ and each integer $t$ with $|t|\le2\sqrt p$, including $t=0$,
\begin{equation}\label{eq:Deuring}
 \frac1p\#\{u\in U_p: |a_p(E_u)|=|t|\}
 \ll \frac{\log^2(2p)}{\sqrt p}.
\end{equation}
For every prime $p$ and every integer $d\ge1$,
\begin{equation}\label{eq:tailp}
 V_{\nu_p}(d)\ll \frac{\log^2(2p)}{d^2}.
\end{equation}
The implied constants are absolute.
\end{lemma}

\begin{proof}
Put $s=t^2-4p$, which is strictly negative because $p$ is prime.
For a negative quadratic discriminant $w$, let $h(w)$ be the class
number of the order of discriminant $w$, and let $\omega(w)$ be the
number of its units. With the normalization
\[
 \mathcal H(s)=2\sum_{\substack{f\ge1,\ f^2\mid s\\
                           s/f^2\equiv0,1\pmod4}}
                  \frac{h(s/f^2)}{\omega(s/f^2)},
\]
Deuring's theorem gives $(p-1)\mathcal H(s)/2$ nonsingular short
Weierstrass equations over $\F_p$ of trace $t$
\cite[Lemma~2.1]{ADJ}. The formula applies also at $t=0$.
For each generic invariant of absolute trace $|t|$, at least one
of its two twists has trace $t$. The isomorphism class of that
twist contributes $(p-1)/2$ distinct equations, since scaling by
$\F_p^\times$ has stabilizer $\{\pm1\}$. Hence the number of such
invariants is at most $\mathcal H(s)$.

For the quadratic Dirichlet character
$\chi_w(n)=(\frac{w}{n})$ given by the Kronecker symbol, the class
number formula gives
\[
 \frac{2h(w)}{\omega(w)}
 =\frac{\sqrt{|w|}}{\pi}L(1,\chi_w),
 \qquad L(1,\chi_w)=\sum_{n\ge1}\frac{\chi_w(n)}{n}.
\]
The first $|w|$ terms have absolute sum $O(\log(2|w|))$. This
nonprincipal character has mean zero over a period of length $|w|$.
Its partial sums are bounded by $|w|$, so partial summation bounds
the remaining tail by $O(1)$. Since $\sqrt{|s|}\le2\sqrt p$, it follows
that
\[
 \mathcal H(s)\ll\sqrt p\log(2p)
          \sum_{f\le2\sqrt p}\frac1f
       \ll\sqrt p\log^2(2p).
\]
Division by $p$ proves \eqref{eq:Deuring}.

For nonzero trace, $d\mid D(a_p(E_u))$ is equivalent to
$d^2\mid a_p(E_u)$. Hasse's bound leaves at most
$\lfloor2\sqrt p/d^2\rfloor$ positive multiples of $d^2$ for the
absolute trace. Summing \eqref{eq:Deuring} over these values proves
\eqref{eq:tailp} for $p>3$. The definition of $V_{\nu_p}$ excludes
the value zero even when $d=1$, and consequently $V_{\nu_p}(d)=0$
for $p=2,3$.
\end{proof}

\subsection{Small levels and the determinant}
For each prime the determinant in \eqref{eq:CH} is fixed. Averaging
over primes in the reduced residue classes of $d^2$ supplies the
uniform determinant in the full matrix law.

\begin{lemma}[Divisibility at small levels]\label{lem:vertical-small}
For fixed $B,H>0$, uniformly in the integers $1\le d\le L^B$,
\begin{equation}\label{eq:small}
 V_{\bar\nu_x}(d)=v(d)+O_{B,H}(L^{-H}).
\end{equation}
\end{lemma}

\begin{proof}
Take $2\le d\le L^B$, set $m=d^2$ and define
$C_m=\{g\in G_m:\tr g=0\}$. For a unit $a$ modulo $m$, put
\[
 c_m(a)=\frac{\#\{g\in C_m:\det g=a\}}{|\SL_2(\Z/m\Z)|}.
\]
For $p>3$ prime to $m$, the set $C_m$ satisfies the hypotheses of
Lemma~\ref{lem:vertical-frobenius}. Its congruence includes every
curve of integer trace zero. Removing these curves by
\eqref{eq:Deuring} gives
\[
 V_{\nu_p}(d)=c_m(p\bmod m)
 +O\!\left(\frac{m^7+\log^2(2p)}{\sqrt p}\right).
\]
If $p>3$ divides $m$, then $d\ge p$ and $d^2>2\sqrt p$, so the
positive divisibility event is empty. At $p=2,3$ it is empty by
definition. Write $\pi(x;m,a)$ for the number of primes $p\le x$
congruent to $a$ modulo $m$. Since $0\le c_m(a)\le1$, including
the primes $2,3$ when they are units costs at most $2/\pi(x)$.
Using $\pi(x)\gg x/L$ and $\sum_{n\le x}n^{-1/2}\le2\sqrt x$, we
obtain
\[
 V_{\bar\nu_x}(d)=
 \sum_{a\in(\Z/m\Z)^\times} c_m(a)\frac{\pi(x;m,a)}{\pi(x)}
 +O\!\left(\frac{m^7L+L^3}{\sqrt x}\right).
\]
Here $m\le L^{2B}$, so the error is $O_{B,H}(L^{-H})$.

The prime-counting form of Siegel--Walfisz
\cite[Corollary~11.21]{MVbook}, applied at moduli $m$ and $1$, gives
\[
 \frac{\pi(x;m,a)}{\pi(x)}
 =\frac1{\varphi(m)}+O_{B,H'}(L^{-H'})
 \qquad (m\le L^{2B},\ (a,m)=1)
\]
for every fixed $H'>0$. There are at most $L^{2B}$ terms in the
determinant sum, so taking $H'=H+2B+1$ bounds its total error by
$O_{B,H}(L^{-H})$. All determinant fibers have equal size, whence
\[
 \frac{1}{\varphi(m)}\sum_{a\in(\Z/m\Z)^\times}c_m(a)
 =\frac{|C_m|}{|G_m|}=v(d).
\]
The last equality uses the reduction of Haar probability modulo $d^2$
as in \eqref{eq:v}.

Finally $v(1)=1$, whereas $V_{\bar\nu_x}(1)=1-\bar\nu_x(0)$. For
$p>3$, the two exceptional invariants have mass $2/p$, and the generic
invariants of trace zero have mass $O(p^{-1/2}\log^2(2p))$ by
\eqref{eq:Deuring}. Averaging these bounds and including the two
small primes gives $\bar\nu_x(0)\ll L^3/\sqrt x$. This proves
\eqref{eq:small} at $d=1$.
\end{proof}

\begin{proposition}[The averaged finite-field law]\label{prop:vertical}
For every fixed $0\le\theta<1$ and $A>0$ one has
\begin{equation}\label{eq:vertical}
 \Da_\theta(\bar\nu_x,\rgl)\ll_{A,\theta} L^{-A}.
\end{equation}
\end{proposition}

\begin{proof}
By \eqref{eq:v} and \eqref{eq:tailp},
$V_{\bar\nu_x}(d)+v(d)\ll L^2/d^2$. The divisor sum satisfies
$\sum_{d\le y}\tau(d)=\sum_{h\le y}\lfloor y/h\rfloor\ll y\log(2y)$
for $y\ge1$. Summing over the intervals $(2^nV,2^{n+1}V]$,
$n\ge0$, therefore gives
\[
 \sum_{d>V} d^{\theta-2}\tau(d)
 \ll_\theta V^{\theta-1}\log(2V)
 \qquad(V\ge1),
\]
since $\sum_{n\ge0}(n+1)2^{-n(1-\theta)}<\infty$. This also verifies
the summability hypothesis of Lemma~\ref{lem:inv}. Splitting its
inversion bound \eqref{eq:inversion} at $V=L^B$ and using
\eqref{eq:small} below $V$ gives
\[
 \Da_\theta(\bar\nu_x,\rgl)\ll_{B,H,\theta}
 L^{-H} V^{1+\theta}\log(2V)+L^2 V^{\theta-1}\log(2V).
\]
Choose $B(1-\theta)>A+3$ and then $H>A+B(1+\theta)+2$ to obtain
\eqref{eq:vertical}.
\end{proof}

\section{Local spacing for prime denominators}\label{sec:sieve}

The finite-field estimate of Proposition~\ref{prop:vertical} averages
over all residues at each prime. To compare it with the average over
integers $|j|\le J$, we need the large sieve at the frequencies
\[
 \mathcal R_Q=\{a/p\bmod 1:p\le Q\text{ prime},\ 1\le a<p\}.
\]
For $\delta>0$ write
\[
 M_Q(\delta)=\sup_{\alpha\in\mathbb R/\Z}
     \#\{z\in\mathcal R_Q:\|z-\alpha\|_{\mathbb R/\Z}\le\delta\},
\]
where the norm is distance to the nearest integer. Fix $0<\eps<1$,
$Q\ge2$ and an integer $N$ with $Q\le N\le Q^{2-\eps}$.
The two bounds in Theorem~\ref{thm:D} come from counting these
frequencies in arcs of radius comparable to $1/N$.

\subsection{An upper bound for the number of fractions in an arc}
A rational approximation to the center turns proximity to the arc
into a congruence on the prime denominator. We count the resulting
primes in short intervals and sum over the allowed congruences.

\begin{lemma}\label{lem:prime-arc-upper}
Uniformly in $N$ and $Q$ in the stated range, one has
\begin{equation}\label{eq:spacing}
 M_Q(1/N)\ll_\eps\frac{Q^2}{N\log Q}\,\lgl(N/Q).
\end{equation}
\end{lemma}

\begin{proof}
Put $\xi=Q/N\le1$. For any real representative of the center
$\alpha$, Dirichlet's approximation theorem with parameter
$\lfloor\sqrt N\rfloor\ge\sqrt N/2$ gives a reduced fraction $b/q$
such that
\[
 \alpha=b/q+\beta,\qquad 1\le q\le\sqrt N,\qquad
 |\beta|\le \frac{2}{q\sqrt N}.
\]
If $a_0/p$ belongs to the arc, choose $a\equiv a_0\pmod p$
with $|a-p\alpha|\le p/N\le\xi$. In particular $p\nmid a$.
For each prime $p\mid q$ this permits at most three integers $a$.
There are at most $\log q/\log 2$ such primes, and their contribution
is $O_\eps(Q^2/(N\log Q))$, since $q\le Q$ and
$Q^2/N\ge Q^\eps$.

For $p\nmid q$ form the integer
\begin{equation}\label{eq:h}
 h=qa-bp,\qquad (h,q)=1,\qquad |h-qp\beta|\le q\xi.
\end{equation}
Indeed $(bp,q)=1$, and $h\ne0$ since $p\nmid qa$. Hence
$0<|h|\le H:=q(Q|\beta|+\xi)$. For each $h$, the congruence
$bp\equiv-h\pmod q$ puts $p$ in one reduced residue class
(the unique class if $q=1$). If $\beta\ne0$ then
$|p-h/(q\beta)|\le\xi/|\beta|$. The allowed interval inside
$[2,Q]$ therefore has length at most
\[
 U=\begin{cases}
    \min(Q,2\xi/|\beta|),&\beta\ne0,\\
    Q,&\beta=0.
   \end{cases}
\]
The choice of approximation gives
\begin{equation}\label{eq:U}
 U/q\ge Q/\sqrt N\ge Q^{\eps/2},\qquad HU\le3qQ\xi.
\end{equation}
For the first bound use $q\le\sqrt N$ and, if $\beta\ne0$,
$2\xi/(q|\beta|)\ge\xi\sqrt N=Q/\sqrt N$.
The second follows from $U|\beta|\le2\xi$ and $U\le Q$.

If the interval is nonempty with left endpoint $v$, it is
contained in $(v-1,v-1+2U]$ since $v\ge2$ and $U>1$.
By the Brun--Titchmarsh inequality \cite[Theorem~2]{MV}, the
number of primes in the selected class is at most
\[
 \frac{4U}{\varphi(q)\log(2U/q)}
 \ll_\eps \frac{U}{\varphi(q)\log Q}.
\]
Here $2U>q$ and the logarithmic saving follows from \eqref{eq:U}.
Each pair $(h,p)$ determines the lift $a=(bp+h)/q$.

To count the possible $h$, we use $q/\varphi(q)\ll\lgl(q)$.
Indeed, for large $q$, Mertens' product estimate
\cite[\S2.2]{MVbook} bounds the product of $(1-1/\ell)^{-1}$ over
primes $\ell\le\log q$ by $O(\log\log q)$. The logarithm of the
product over $\ell\mid q$ with $\ell>\log q$ is at most
$2\sum_{\ell\mid q,\ \ell>\log q}1/\ell=O(1)$, since $q$ has at most
$\log q/\log 2$ distinct prime factors. Enlarging the constant covers
small $q$, including $q=1$.

If $q\ge\xi^{-2}$, then $H\ge q\xi\ge\sqrt q$. M\"obius inversion
and the divisor bound $\tau(q)\ll q^{1/4}$ give
\[
 \#\{0<|h|\le H:(h,q)=1\}
 =2\sum_{d\mid q}\mu(d)\lfloor H/d\rfloor
 =2H\frac{\varphi(q)}q+O(\tau(q))
 \ll H\frac{\varphi(q)}q.
\]
The error is absorbed since $\tau(q)q/(H\varphi(q))
\ll q^{-1/4}\lgl(q)\ll1$. If $q<\xi^{-2}$, there are at most $2H$
nonzero integers to consider, and $q/\varphi(q)\ll\lgl(1/\xi)$
because $\log q<2\log(1/\xi)$. In either case, the contribution
from $p\nmid q$ is
\[
 \ll_\eps \frac{HU}{q\log Q}\lgl(1/\xi)
 \ll_\eps \frac{Q^2}{N\log Q}\lgl(N/Q)
\]
by \eqref{eq:U}. Adding the primes dividing $q$ proves the lemma.
\end{proof}

\subsection{A short arc containing many fractions}

To see where the factor $\lgl(N/Q)$ occurs, we choose a denominator
$k$ of order $N/Q$ with many small prime factors. Primes in a single
reduced residue class modulo $k$ then produce fractions near the same
point of denominator $k$.

\begin{lemma}\label{lem:prime-arc-lower}
In the range of Lemma~\ref{lem:prime-arc-upper}, one has
\[
 M_Q(1/(16N))\gg_\eps\frac{Q^2}{N\log Q}\,\lgl(N/Q).
\]
\end{lemma}

\begin{proof}
Put $r=N/Q$. We first find an integer $k$ such that
\begin{equation}\label{eq:k}
 32r\le k\le64r,\qquad \frac{k}{\varphi(k)}\gg\lgl(r).
\end{equation}
For large $r$, take $y=\tfrac12\log r$ and
$P=\prod_{\ell\le y}\ell$.
The prime number theorem gives $\log P\sim y$, so $P\le r$.
Put $k=P\lceil32r/P\rceil$. Then $32r\le k\le33r$, and
\[
 \frac{k}{\varphi(k)}
 \ge \prod_{\ell\mid P}(1-1/\ell)^{-1}
 \ge \sum_{n\le y}\frac1n\gg\lgl(r).
\]
The finite Euler product contains the term $1/n$ for every $n\le y$.
For bounded $r\ge1$, take $k=\lceil32r\rceil$ and use
$k/\varphi(k)\ge1$.

Since $r\le Q^{1-\eps}$, for $Q$ sufficiently large in terms of
$\eps$ we have $k<Q/2$. The prime number theorem gives
$\gg Q/\log Q$ primes in $(Q/2,Q]$, all coprime to $k$.
Some reduced class modulo $k$ therefore contains
$\gg Q/(\varphi(k)\log Q)$ of these primes. Let $1\le b<k$ be the
inverse of this class modulo $k$. For every prime $p$ in the class,
$a=(bp-1)/k$ is an integer with $1\le a<p$, and
\[
 \left|\frac ap-\frac bk\right|=\frac1{kp}\le\frac1{16N}.
\]
Distinct primes give distinct reduced fractions. Thus the arc about
$b/k$ contains $\gg Q/(\varphi(k)\log Q)$ points, which is
$\gg Q^2\lgl(r)/(N\log Q)$ by \eqref{eq:k}.
For bounded $Q$ in terms of $\eps$, the target quantity is bounded
in terms of $\eps$ and the arc centered at $1/2$ contains that fraction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:D}]
Let $M=M_Q(1/N)$. Order the points of $\mathcal R_Q$ arbitrarily
and assign each to one of $M$ sets containing no earlier point
within distance $1/N$ of it. The arc centered at the new point
contains at most $M-1$ earlier points, so a set is always available.
The classical additive large sieve \cite[Theorem~1]{MV} bounds the
constant in \eqref{eq:primeLS} on each such set by $N+(1/N)^{-1}=2N$.
For a singleton the same bound follows from Cauchy--Schwarz.
Summing over the sets gives $\Delta(N,Q)\le2NM$, and
Lemma~\ref{lem:prime-arc-upper} yields the upper bound.

For the reverse inequality, choose a center $\alpha$ attaining
$M_Q(1/(16N))$ and take $c_n=\expo{-n\alpha}$ for $1\le n\le N$.
For every $z$ in this arc choose a real representative $s$ of
$z-\alpha$ with $|s|\le1/(16N)$. Since $|2\pi n s|\le\pi/8$,
the real part of $\sum_{n=1}^N\expo{ns}$ is at least $N\cos(\pi/8)$.
Keeping just these frequencies in \eqref{eq:primeLS} and using
$\sum_{n=1}^N|c_n|^2=N$ gives
\[
 \Delta(N,Q)\ge N\cos^2(\pi/8)\,M_Q(1/(16N)).
\]
Lemma~\ref{lem:prime-arc-lower} now gives the lower bound
in \eqref{eq:sharpLS}.
\end{proof}

The upper bound will enter the transfer to integral parameters
through the dual form of \eqref{eq:primeLS}. In that application
the coefficient at $a/p$ is a Fourier coefficient of a function
on $\F_p$.

\section{From finite fields to integral parameters}\label{sec:transfer}

Proposition~\ref{prop:vertical} averages a law over residue classes
at each prime. For an integral parameter $j$, the same integer
selects one residue class at every prime. We first estimate the
fluctuations caused by this choice, then compare the resulting
observations with those of the curve $E_j$.

Throughout this section $J\ge x\ge3$, $L=\log x$, and $K=2\lfloor J\rfloor+1$.
Let $\E_J$ be expectation for the uniform measure on all $K$ integers
$|j|\le J$, and put $\|Z\|_{q,J}=(\E_J|Z|^q)^{1/q}$ for $q=1,2$.
We reserve $\avej$ and $\ms{\cdot}$ for the non-CM family $\JJ$.
Using the function $D_p$ of \sref{sec:vertical}, define a probability
measure on $\zeron$ for every integer $j$ by
\[
 Q_{j,x}(d)=\frac1{\pi(x)}
       \sum_{p\le x}\one_{\{D_p(j\bmod p)=d\}}\qquad(d\ge0).
\]
Its natural reference measure is $\bar\nu_x$, the average of the
laws $\nu_p$ of $D_p$ for uniform residues modulo $p$.

\begin{lemma}[Transfer by the dual large sieve]\label{lem:transfer}
For each prime $p\le x$ let $f_p:\F_p\to\C$, with mean
$\bar f_p=p^{-1}\sum_{u\in\F_p}f_p(u)$, and put
\[
 Z(j)=\frac1{\pi(x)}\sum_{p\le x}\big(f_p(j\bmod p)-\bar f_p\big),
 \qquad
 W=\frac1{\pi(x)}\sum_{p\le x}\frac1p\sum_{u\in\F_p}|f_p(u)|^2 .
\]
Then for each fixed $B>0$,
\begin{equation}\label{eq:transfer}
 \|Z\|_{2,J}\ll_B(\ps+L^{-B})\sqrt W .
\end{equation}
\end{lemma}

\begin{proof}
For $a\bmod p$ use the Fourier coefficients
$\widehat f_p(a)=p^{-1}\sum_{u\in\F_p}f_p(u)\expo{-au/p}$.
The coefficient at zero is $\bar f_p$. Fourier inversion and
Parseval's identity give
\begin{align*}
 \pi(x)Z(j)&=\sum_{p\le x}\sum_{a=1}^{p-1}
       \widehat f_p(a)\expo{ja/p},\\
 \sum_{p\le x}\sum_{a=1}^{p-1}|\widehat f_p(a)|^2
 &=\sum_{p\le x}\left(\frac1p\sum_{u\in\F_p}|f_p(u)|^2-
                 |\bar f_p|^2\right)\le \pi(x)W .
\end{align*}
The matrix in \eqref{eq:primeLS} and its transpose have the same
Euclidean operator norm, since the transpose is the complex
conjugate of the adjoint. Writing $j=n-\lfloor J\rfloor-1$ for
$1\le n\le K$ multiplies each coefficient in the first identity by
a factor of modulus one. The transposed inequality with $N=K$
and $Q=x$ therefore gives
$\sum_{|j|\le J}|\pi(x)Z(j)|^2\le\Delta(K,x)\pi(x)W$. Hence
\begin{equation}\label{eq:dual}
 \|Z\|_{2,J}^2\le\frac{\Delta(K,x)}{K\pi(x)}W.
\end{equation}
We have $x\le J\le K\le3J$. If $K\le x^{5/4}$, the upper bound
in Theorem~\ref{thm:D} with $\eps=3/4$ and $\pi(x)\gg x/L$ give
\[
 \frac{\Delta(K,x)}{K\pi(x)}
 \ll \frac{x}{K}\lgl(K/x)
 \ll \frac{x}{J}\lgl(J/x)=\ps^2.
\]
Here $\lgl(3r)\le\lgl(r)+\log(1+\log3)$ and $\lgl(r)\ge1$
for $r\ge1$. If $K>x^{5/4}$, distinct reduced fractions in
\eqref{eq:primeLS} have circular distance at least $x^{-2}$,
as follows by taking a common denominator. The classical large
sieve \cite[Theorem~1]{MV} then gives $\Delta(K,x)\le K+x^2$, so
\[
 \frac{\Delta(K,x)}{K\pi(x)}
 \ll \frac{L}{x}+\frac{xL}{K}
 \ll Lx^{-1/4}\ll_B L^{-2B}.
\]
Taking square roots in \eqref{eq:dual} proves \eqref{eq:transfer}.
\end{proof}

\subsection{Bounded tests and weighted discrepancies}
A single bounded test gives one function $f_p$ per prime. Total
variation allows the test to vary with $j$, so we estimate the
absolute discrepancies of individual atoms and then sum them.
The weighted estimate uses the same decomposition.

\begin{proposition}[The law on integral residues]\label{prop:residuelaw}
For each fixed $A>0$, uniformly for $J\ge x\ge3$, one has
\begin{equation}\label{eq:testQ}
 \sup_{|F|\le1}\big\|\testlaw{Q_{j,x}}{F}-\testlaw{\rgl}{F}\big\|_{2,J}
 \ll_A\ps+L^{-A},
\end{equation}
where the supremum runs over functions $F:\zeron\to\C$ common to
all $j$. For the weighted discrepancies one has
\begin{equation}\label{eq:qvec}
 \big\|\Da_\theta(Q_{j,x},\rgl)\big\|_{q,J}
 \ll_{A,\theta}
 \begin{cases}
 \ps\log(e/\ps)+L^{-A} & \theta=0,\quad q=1,2,\\
 \ps^{1-\theta}+L^{-A} & 0<\theta<1,\quad q=1,\\
 \ps^{1-\theta}+L^{-A} & 0<\theta<1/2,\quad q=2.
 \end{cases}
\end{equation}
\end{proposition}

\begin{proof}
Fix $F$ with $|F|\le1$ and take $f_p(u)=F(D_p(u))$ in
Lemma~\ref{lem:transfer}. Then $W\le1$ and
$\pi(x)^{-1}\sum_{p\le x}\bar f_p=\testlaw{\bar\nu_x}{F}$.
The triangle inequality and \eqref{eq:transfer} with $B=A$ give
\[
 \big\|\testlaw{Q_{j,x}}{F}-\testlaw{\rgl}{F}\big\|_{2,J}
 \ll_A \ps+L^{-A}+2\TV(\bar\nu_x,\rgl).
\]
Since $\TV\le\Da_0$, Proposition~\ref{prop:vertical} bounds the last
term by $O_A(L^{-A})$, proving \eqref{eq:testQ} uniformly in $F$.

For \eqref{eq:qvec} fix $0\le\theta<1$. Set $B=(A+1)/(1-\theta)$ and
\[
 t=\min(1,\ps+L^{-B}),\qquad R=\lfloor1/t\rfloor,\qquad
 h_\theta(R)=
 \begin{cases}
 \log(2R)&\theta=0,\\
 R^\theta&\theta>0 .
 \end{cases}
\]
We have $0<t\le1$ and $\ps+L^{-B}\le2t$, since $\ps\le1$ and
$L>1$. For $d\ge1$ the test $f_p(u)=\one_{\{D_p(u)=d\}}$ has
$W=\bar\nu_x(d)$ and $Z(j)=Q_{j,x}(d)-\bar\nu_x(d)$. Thus the
triangle inequality in $L^2$ and \eqref{eq:transfer} give
\begin{align}
 \left\|\sum_{d\le R}d^\theta
     |Q_{j,x}(d)-\bar\nu_x(d)|\right\|_{2,J}
 &\ll_B t\sum_{d\le R}d^\theta\sqrt{\bar\nu_x(d)}
 \notag\\
 &\ll_{B,\theta} t\left(h_\theta(R)+
    R^{(1+\theta)/2}\Da_\theta(\bar\nu_x,\rgl)^{1/2}\right).
 \label{eq:smallatoms}
\end{align}
For the last inequality, write
$\sqrt{\bar\nu_x(d)}\le\sqrt{\rgl(d)}
+\sqrt{|\bar\nu_x(d)-\rgl(d)|}$. Since
$\rgl(d)\le V_{\rgl}(d)\ll d^{-2}$ by \eqref{eq:v}, the first
term contributes $O(\sum_{d\le R}d^{\theta-1})=O_\theta(h_\theta(R))$
inside the sum. Cauchy--Schwarz bounds the contribution of the
second term by
\[
 \left(\sum_{d\le R}d^\theta\right)^{1/2}
    \Da_\theta(\bar\nu_x,\rgl)^{1/2}
 \le R^{(1+\theta)/2}\Da_\theta(\bar\nu_x,\rgl)^{1/2}.
\]
Now $R\le1/t$ gives $t R^{(1+\theta)/2}\le t^{(1-\theta)/2}\le1$.
Using \eqref{eq:vertical} with log exponent $2A$, we obtain the
bound $O_{A,\theta}(t h_\theta(R)+L^{-A})$ in \eqref{eq:smallatoms}.
It holds in $L^1$ as well, by Cauchy--Schwarz.

For the complementary range put $T_R(\lambda)=\sum_{d>R}d^\theta\lambda(d)$.
By \eqref{eq:v},
$T_R(\rgl)\ll\sum_{d>R}d^{\theta-2}\le R^{\theta-1}/(1-\theta)$.
Consequently \eqref{eq:vertical} gives
\begin{equation}\label{eq:vertT}
 T_R(\bar\nu_x)\le T_R(\rgl)+\Da_\theta(\bar\nu_x,\rgl)
       \ll_{A,\theta} R^{\theta-1}+L^{-A}.
\end{equation}
Each residue modulo $p$ occurs at most $K/p+1$ times among $|j|\le J$,
and $p\nu_p(d)$ residues have value $d$. Hence
\[
 \E_J Q_{j,x}(d)
 \le\frac1{\pi(x)}\sum_{p\le x}\left(1+\frac pK\right)\nu_p(d)
 \le(1+x/K)\bar\nu_x(d).
\]
Multiplying by $d^\theta$ and summing over $d>R$, we obtain, since $x\le K$,
\begin{equation}\label{eq:averageT}
 \E_J T_R(Q_{j,x})\le (1+x/K)T_R(\bar\nu_x)
        \ll_{A,\theta} R^{\theta-1}+L^{-A}.
\end{equation}
For a second-moment estimate take $0\le\theta<1/2$. Apply
Lemma~\ref{lem:transfer} to the function equal to $D_p(u)^\theta$
on $D_p(u)>R$ and zero elsewhere. Then
$Z(j)=T_R(Q_{j,x})-T_R(\bar\nu_x)$ and
\[
 W=\sum_{d>R}d^{2\theta}\bar\nu_x(d)
 \le\sum_{d\ge1}d^{2\theta}\rgl(d)+\Da_{2\theta}(\bar\nu_x,\rgl)
 \ll_\theta 1.
\]
Indeed, the series is bounded by a constant times
$\sum_{d\ge1}d^{2\theta-2}$, which converges for $2\theta<1$,
and \eqref{eq:vertical} applies at the same weight $2\theta$.
The triangle inequality, \eqref{eq:transfer} and \eqref{eq:vertT} now give
\begin{equation}\label{eq:rmsT}
 \|T_R(Q_{j,x})\|_{2,J}
 \ll_{A,\theta} t+R^{\theta-1}+L^{-A}.
\end{equation}

The weighted absolute discrepancies between $Q_{j,x}$ and $\bar\nu_x$
above $R$ sum to at most $T_R(Q_{j,x})+T_R(\bar\nu_x)$.
For $q=1$ use \eqref{eq:averageT}, and for $q=2$ use \eqref{eq:rmsT}.
Adding \eqref{eq:smallatoms}, \eqref{eq:vertT}, and the deterministic
distance $\Da_\theta(\bar\nu_x,\rgl)$ gives, in the stated ranges,
\[
 \|\Da_\theta(Q_{j,x},\rgl)\|_{q,J}
 \ll_{A,\theta} t h_\theta(R)+t+R^{\theta-1}+L^{-A}.
\]
Since $(2t)^{-1}\le R\le t^{-1}$, the first three terms are
$O_\theta(t^{1-\theta})$ for $\theta>0$ and $O(t\log(e/t))$ for
$\theta=0$, including the case $R=1$. For $0<\theta<1$,
subadditivity of $u^{1-\theta}$ gives
$t^{1-\theta}\le\ps^{1-\theta}+L^{-B(1-\theta)}$, where $B(1-\theta)=A+1$.
For $\theta=0$ set $u=\max(\ps,L^{-B})$. Since $u\le t\le2u$,
$t\log(e/t)\le2u\log(e/u)$. If $u=L^{-B}$ this last expression is
$O_A(L^{-A})$ because $B=A+1$. If $u=\ps$ it gives the first line
of \eqref{eq:qvec}.
\end{proof}

\subsection{Primes of bad reduction and exceptional fibers}
It remains to restrict the interval average to $\JJ$ and to replace
the residue observations by those of $E_j$. The first change only
alters the normalization. The second occurs at a set of primes
whose size we can estimate on average without classifying the
reduction at each exceptional fiber.

\begin{proposition}[Comparison with the curve observations]\label{prop:badfibers}
For $j\in\JJ$ let
\[
 \beta_x(j)=\frac1{\pi(x)}
     \#\{p\le x:p\le3\ \text{or}\ p\mid j(j-1728)\}.
\]
Uniformly for $J\ge x\ge3$ one has
\begin{equation}\label{eq:bad}
 \avej\beta_x(j)\ll L^2/x .
\end{equation}
For $0\le\theta<1$ and for $|F|\le1$ one has
\[
 \ms{\Da_\theta(P_{j,x},Q_{j,x})}\ll x^{\theta/4-1/2}L,
 \qquad
 \ms{\testlaw{P_{j,x}}{F}-\testlaw{Q_{j,x}}{F}}\ll x^{-1/2}L .
\]
\end{proposition}

\begin{proof}
Of the $K$ integers $|j|\le J$, at most thirteen are rational CM
invariants, including $0$ and $1728$. Also $j=1$ belongs to $\JJ$
for $J\ge3$ by the list in \cite[Table~3]{BCM}. Thus
$|\JJ|\ge\max(1,K-13)\gg K$. For $p>3$, at most two residue classes
are exceptional and each has at most $K/p+1$ representatives in
the interval. Summing these counts gives
\[
 \avej \beta_x(j)\ll
 \frac{1+\sum_{3<p\le x}(1/p+1/K)}{\pi(x)}\ll \frac{L^2}{x}.
\]
Here $\sum_{p\le x}1/p\le\sum_{2\le n\le x}1/n\le L$,
$\pi(x)\le x\le K$, and $\pi(x)\gg x/L$.

At each prime outside the set defining $\beta_x(j)$, both
$k_j=j/(1728-j)$ and $k_j+1=1728/(1728-j)$ are $p$-adic units.
The equation \eqref{eq:model} is integral with unit discriminant,
so its reduction is the good fiber $E_{j\bmod p}$. The two observations
agree there, also when the trace is zero. At each remaining prime
the residue observation is $0$ by definition. The curve observation
is either $0$ or an integer $d$ with
$d^2\le |a_p(E_j)|\le 2\sqrt p$, by Hasse's bound at good primes.
Thus a single such prime contributes at most
$(\sqrt2\,x^{1/4})^\theta/\pi(x)$ to the discrepancy on positive
atoms and at most $2/\pi(x)$ to the absolute difference of the two
test averages. Summing and using $0\le\beta_x(j)\le1$ gives
\[
 \Da_\theta(P_{j,x},Q_{j,x})\le(\sqrt2\,x^{1/4})^\theta\beta_x(j),
 \qquad
 \ms{\beta_x(j)}\le (\avej\beta_x(j))^{1/2}.
\]
These inequalities and \eqref{eq:bad} give both assertions.
\end{proof}

\begin{proof}[Proof of the full matrix estimates in Theorems~\ref{thm:A} and~\ref{thm:B}]
For every $Z$ on the interval and $q=1,2$, positivity gives
\[
 (\avej |Z|^q)^{1/q}
 \le (K/|\JJ|)^{1/q}\|Z\|_{q,J}\ll\|Z\|_{q,J}.
\]
Apply this to the two discrepancies in Proposition~\ref{prop:residuelaw}.
For bounded tests the triangle inequality and
Proposition~\ref{prop:badfibers} add $O(x^{-1/2}L)$ to
\eqref{eq:testQ}, uniformly in $F$. For each pair $(\theta,q)$
in \eqref{eq:qvec}, the $L^q$ norm of the error from replacing
$Q_{j,x}$ by $P_{j,x}$ is at most its $L^2$ norm, which is
$O(x^{\theta/4-1/2}L)$ by Proposition~\ref{prop:badfibers}.
Both comparison errors are
$O_A(L^{-A})$ for $0\le\theta<1$ since $\theta/4-1/2\le-1/4$.
Finally $\TV(P_{j,x},\rgl)\le\Da_0(P_{j,x},\rgl)$, including
the mass at zero. This proves \eqref{eq:tvmain}, \eqref{eq:testmain}
and the weighted bounds of Theorem~\ref{thm:B} with target $\rgl$.
\end{proof}

\section{The individual adelic law}\label{sec:adelic}

Section~\ref{sec:transfer} compares the prime counts with the Haar
law on $\Grp$. To pass to the image of an individual curve, we
compute the difference of the two laws for curves of index two.
The discriminant controls that difference. A specialization theorem
bounds the number of remaining parameters, and a height estimate
controls their contribution.

\subsection{The character and its signed local laws}\label{subsec:adeliccharacter}
Fix a non-CM curve $E/\Q$ with Weierstrass discriminant $\Delta_E$.
Write $\disc=\disc_E$ for the fundamental discriminant of
$\Q(\sqrt{\Delta_E})$, with $\disc=1$ if $\Delta_E$ is a square.
For any fundamental discriminant $D$, let $\chi_D$ be the quadratic Dirichlet character given by the Kronecker symbol $(D/\cdot)$ on $\widehat\Z^\times$, with $\chi_1=1$.
Let $\epsilon_2$ be the sign of the permutation of the three
nonzero vectors of $\F_2^2$ induced by reduction modulo two.
Define the character $\Xi\colon\Grp\to\{1,-1\}$ by
\begin{equation}\label{eq:character}
 \Xi(g)=\epsilon_2(g_2)\chi_\disc(\det g).
\end{equation}

\begin{lemma}[The discriminant character]\label{lem:serrecharacter}
The subgroup $\ker\Xi$ has index two in $\Grp$ and contains
$\Gamma_E$. If $E$ is a Serre curve, Haar probability on $\Gamma_E$
has density $1+\Xi$ with respect to Haar probability on $\Grp$.
\end{lemma}
\begin{proof}
We give Serre's argument \cite[Proposition~22, pp.~310--311]{Serre}
to fix the sign. The Galois action on the
Vandermonde product of the three roots of the cubic in a short
equation is by $\epsilon_2$, since the roots are the abscissas
of the three nonzero two-torsion points. Its square is the
discriminant of the cubic, which is $1/16$ times the discriminant
of the short Weierstrass equation. Changing Weierstrass equations
multiplies the discriminant by a rational twelfth power. The Weil pairing on torsion identifies
the determinant with the cyclotomic character (the Galois action on
all roots of unity), on which
$\chi_\disc$ describes the same quadratic extension. The two signs
therefore agree on $\Gamma_E$. The matrix $\left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right)$
has determinant one and acts as a transposition modulo two,
so $\Xi$ is nontrivial. Thus for a Serre curve $\Gamma_E=\ker\Xi$
by equality of the indices. Restricting Haar probability to this
subgroup and multiplying by two gives the asserted density.
\end{proof}

The local factors of $\Xi$ determine the correction at each atom.
Factor the discriminant as
\[
 \disc=\disc_2\prod_{\substack{\ell\mid\disc\\\ell>2}}\ell^*,
 \qquad \ell^*=(-1)^{(\ell-1)/2}\ell,\qquad
 \disc_2\in\{1,-4,8,-8\}.
\]
By quadratic reciprocity the nontrivial factors of $\Xi$ have
index set $S=\{2\}\cup\{\ell>2:\ell\mid\disc\}$ and are
\[
 \Xi_2=\epsilon_2\,(\chi_{\disc_2}\circ\det),\qquad
 \Xi_\ell=\eta_\ell\circ\det \quad(\ell\in S,\ \ell>2),
\]
where $\eta_\ell$ is the Legendre symbol modulo $\ell$, extended by
$\eta_\ell(0)=0$ when used on $\F_\ell$.
In particular $\Xi(g)=\prod_{\ell\in S}\Xi_\ell(g_\ell)$.
At two the unipotent above proves nontriviality for every
$\disc_2$, and at an odd prime the determinant is surjective.
For $\ell\in S$ put
\[
 A_\ell(k)=\E_{\Grp_\ell}
     \left[\Xi_\ell(g)\one_{\{\ell^{2k}\mid\tr g\}}\right],
 \qquad B_\ell(k)=A_\ell(k)-A_\ell(k+1)\qquad(k\ge0).
\]
Thus $B_\ell(k)$ is the integral of $\Xi_\ell$ on the event
$\lfloor v_\ell(\tr g)/2\rfloor=k$. The corresponding unsigned
local probabilities from Lemma~\ref{lem:gl} are $P_\ell(0)=b_\ell$
and $P_\ell(k)=\ell^{-2k}$ for $k\ge1$, for every prime $\ell$.

\begin{proposition}[Factorization of the correction]\label{prop:signedproduct}
Suppose that $E$ is a Serre curve. For every integer $d\ge1$,
\begin{equation}\label{eq:correction}
 \rho_E(d)-\rgl(d)=
 \prod_{\ell\in S} B_\ell(v_\ell(d))
 \prod_{\ell\notin S} P_\ell(v_\ell(d)).
\end{equation}
For $0\le\theta<1$ the weighted discrepancy is
\begin{equation}\label{eq:norm}
 \Da_\theta(\rho_E,\rgl)=
 \prod_{\ell\in S}\left(\sum_{k\ge0}\ell^{k\theta}|B_\ell(k)|\right)
 \prod_{\ell\notin S}\left(\sum_{k\ge0}\ell^{k\theta} P_\ell(k)\right).
\end{equation}
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:serrecharacter}, the left side of
\eqref{eq:correction} is the integral of $\Xi$ on $D_\Grp(g)=d$.
Impose the required local exponents on a finite set of primes
containing $S$ and all prime divisors of $d$. Independence gives
the finite product of the corresponding integrals. The indicators
decrease to the indicator of $D_\Grp(g)=d$ almost everywhere as the
sets exhaust the primes, so bounded convergence proves \eqref{eq:correction}.

Now sum its absolute value with weight $d^\theta$ over integers
supported on a finite set containing $S$. Each prime outside this
set contributes $b_\ell$, and their product tends to one since
$\sum_\ell(1-b_\ell)<\infty$. The sums increase to the full discrepancy.
All local sums converge since $|B_\ell(k)|\le P_\ell(k)$, and the
product of the unsigned local sums is the finite $\theta$-moment of
$\rgl$ by independence and Proposition~\ref{prop:individual}.
Every unsigned local sum is one at $\theta=0$. This proves
\eqref{eq:norm}.
\end{proof}

It remains to evaluate the factors supported at primes in $S$.
\begin{samepage}
\begin{lemma}[Signed local trace probabilities]\label{lem:signed}
For each $\ell\in S$ the first nonzero tail occurs at $k=k_0$
as given in the table, and
$A_\ell(k)=A_\ell(k_0)\ell^{-2(k-k_0)}$ for $k\ge k_0$.
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Local character & $k_0$ & $A_\ell(k_0)$\\
\midrule
$\ell>2$ & $1$ & $\eta_\ell(-1)/(\ell(\ell^2-1))$\\
$\ell=2,\ \disc_2=1$ & $1$ & $-1/6$\\
$\ell=2,\ \disc_2=-4$ & $1$ & $-1/12$\\
$\ell=2,\ \disc_2=8$ & $2$ & $1/96$\\
$\ell=2,\ \disc_2=-8$ & $2$ & $-1/96$\\
\bottomrule
\end{tabular}
\end{center}
\end{lemma}
\end{samepage}

\begin{proof}
Each $\Xi_\ell$ is a nontrivial character. Translation by an element
on which it is $-1$ gives $A_\ell(0)=-A_\ell(0)$, hence $A_\ell(0)=0$.
The character $\Xi_\ell$ factors through reduction modulo $\ell$
at odd primes. At two the corresponding moduli are $2,4,8,8$ in
the order of the table. Once $\ell^{2k}$ is a multiple of the
relevant modulus, the character stays fixed on every lift.
Thus lifting by two further digits gives $A_\ell(k+1)=\ell^{-2}A_\ell(k)$ by uniformity of the trace digits.
It remains to compute the initial values.

\step{1}{Odd primes}
For $u\in\F_\ell^\times$, a trace-zero matrix
$\left(\begin{smallmatrix}a&b\\c&-a\end{smallmatrix}\right)$ of
determinant $u$ satisfies $bc=-u-a^2$. For each $a$ there are
$\ell-1$ pairs if the right hand side is nonzero and $2\ell-1$
otherwise. The number of these matrices is therefore
$\ell(\ell-1)+\ell(1+\eta_\ell(-u))=\ell(\ell+\eta_\ell(-u))$.
Multiplying by $\eta_\ell(u)$ and summing over $u\ne0$ eliminates
the constant term since $\sum_{u\ne0}\eta_\ell(u)=0$, whereas
$\eta_\ell(u)\eta_\ell(-u)=\eta_\ell(-1)$ throughout. Dividing
by $|G_\ell|$ and imposing the next trace digit gives
\[
 A_\ell(1)=\frac{\ell(\ell-1)\eta_\ell(-1)}
                 {\ell|G_\ell|}
           =\frac{\eta_\ell(-1)}{\ell(\ell^2-1)}.
\]

\step{2}{The sign and the character of conductor four}
In $G_2$ the trace-zero elements are the identity and the three
transpositions. The sign is positive at the first and negative
at the other three. Each residue has mass $1/6$, and an additional
trace digit costs $1/2$. This gives $A_2(1)=(1-3)/12$ if $\disc_2=1$.

For a transposition modulo two, the trace and determinant digits
at every lift from $2^n$ to $2^{n+1}$, $n\ge1$, are independently
uniform. Indeed changing $g$ to $g+2^n H$ changes the two digits,
up to fixed additive constants, by the linear forms
below. Here $\operatorname{adj}(g)$ is the adjugate matrix.
\[
 \tr H,\qquad \tr(\operatorname{adj}(g)H)\pmod2.
\]
The pairing $(B,H)\mapsto\tr(BH)$ is nondegenerate over
$\F_2$, as taking $H$ with a single nonzero entry extracts
the transposed entry of $B$. Moreover
$\operatorname{adj}(g)=(\tr g)I-g$ is nonscalar modulo two.
Hence the two forms are independent and their joint map has
four preimages of every pair of bits. In particular, after fixing
the trace digit the determinant is equally likely to be $1$ or
$3$ modulo four. The transpositions therefore contribute zero for
the character of conductor four. Over the identity write
$g=I+2H$. The condition $4\mid\tr g$ makes $\tr H$ odd, so
$\det g\equiv1+2\tr H\equiv3\bmod4$. The remaining mass $1/12$
has character $-1$, as asserted.

\step{3}{Characters of conductor eight}
Left multiplication by $\operatorname{diag}(5,1)$ preserves
the matrix modulo four and reverses either character of conductor
eight, since $\chi_8(5)=\chi_{-8}(5)=-1$.
Haar invariance thus gives $A_2(1)=0$. For $A_2(2)$ impose $16\mid\tr g$.
Over a transposition the determinant digit in lifting from four to
eight is uniform given the trace digit. The final trace digit is
uniform above every lift modulo eight. Thus these residues contribute
zero again. Over the identity write $g=I+2H$ as above. Now
$\tr H\equiv-1\bmod8$ and
\[
 \det g\equiv 7+4\det H\pmod8.
\]
Given this trace condition, $H$ modulo two is uniform among
matrices of trace one. Indeed, for any three entries of $H$
modulo eight, including just one diagonal entry, the trace
condition fixes the other diagonal entry. Modulo two the diagonal entries have product zero and
the off-diagonal entries are independent uniform bits. Thus
$\det H$ is odd with probability $1/4$. The values of $\chi_8$
at $7,3$ are $1,-1$, respectively, with opposite signs for
$\chi_{-8}$. The conditional means are $1/2,-1/2$ and the mass
over the identity with $16\mid\tr g$ is $(1/6)(1/8)=1/48$.
This proves the last two lines.
\end{proof}

\subsection{The exact distance and a weighted bound}\label{subsec:serredistance}
The signs in Lemma~\ref{lem:signed} determine the change at a
specified atom. Taking absolute values gives the following estimate
for the whole law.

\begin{proposition}[Discrepancy for a Serre curve]\label{prop:serrediscrepancy}
For a Serre curve $E/\Q$ the total variation is given by
\eqref{eq:exactTV}. Its squarefree density satisfies
\begin{equation}\label{eq:squarefreesign}
 \delta_E-\delta_{\rm gl}
   =-\delta_{\rm gl}\frac{A_2(1)}{b_2}
       \prod_{\substack{\ell\mid\disc_E\\\ell>2}}
         \frac{-\eta_\ell(-1)}{\ell(\ell^2-1)b_\ell}.
\end{equation}
Consequently $\delta_E=\delta_{\rm gl}$ exactly when $8\mid\disc_E$.
In that case $\rho_E(2)\ne\rgl(2)$. For $0\le\theta<1$ there
is a constant $C_\theta\ge1$ depending only on $\theta$ such that
\begin{equation}\label{eq:weightdisc}
 \Da_\theta(\rho_E,\rgl)
 \ll_\theta \prod_{\substack{\ell\mid\disc_E\\\ell>2}}
                         C_\theta\ell^{\theta-3}.
\end{equation}
\end{proposition}
\begin{proof}
For every row of Lemma~\ref{lem:signed},
$B_\ell(k_0-1)=-A_\ell(k_0)$, and the subsequent differences
all have the sign of $A_\ell(k_0)$ and sum to it. Hence
$\sum_k|B_\ell(k)|=2|A_\ell(k_0)|$. As the two laws have no
mass at zero, $\TV=\Da_0/2$. Inserting these values into
\eqref{eq:norm} gives
\[
 \TV(\rho_E,\rgl)=
 |A_2(k_0)|\prod_{\substack{\ell\in S\\\ell>2}}2|A_\ell(1)|,
\]
where $k_0$ is the index in the row at two. Substitution from
the table gives the three values of $c_2(\disc_E)$ in \eqref{eq:exactTV}.
At $d=1$ we have $B_\ell(0)=-A_\ell(1)$ and $\prod_\ell b_\ell=\delta_{\rm gl}$.
Equation~\eqref{eq:correction} therefore gives \eqref{eq:squarefreesign}.
Its odd factors are nonzero, and $A_2(1)=0$ exactly for
$\disc_2=\pm8$. In those two cases $B_2(1)=-A_2(2)\ne0$,
so the same product at $d=2$ is nonzero. The distinguishing
trace condition at two is $16\mid\tr g_2$.

For $0\le\theta<1$ and every odd $\ell\in S$, summing the geometric progression gives
\[
 \sum_{k\ge0}\ell^{k\theta}|B_\ell(k)|
 =\frac1{\ell(\ell^2-1)}
 \left(1+\frac{\ell^\theta(1-\ell^{-2})}{1-\ell^{\theta-2}}\right)
 \le C_\theta\ell^{\theta-3},
\]
with $C_\theta$ independent of $\ell$, since
$1-\ell^{\theta-2}\ge1-3^{\theta-2}>0$.
The factor at two is bounded in terms of $\theta$ by
$\sum_{k\ge0}2^{k\theta}P_2(k)$. Each unsigned factor in
\eqref{eq:norm} is at least one, so their product outside $S$ is
bounded by the full $\theta$-moment of $\rgl$. This proves
\eqref{eq:weightdisc}.
\end{proof}

\subsection{Specialization and summation over the discriminant}\label{subsec:adelicmean}
To use Proposition~\ref{prop:serrediscrepancy} in the family
\eqref{eq:model}, we first relate the discriminant and the index
to the parameter $j$.

\begin{lemma}[Change of rational model]\label{lem:adelictwist}
Let $E$ and $E'$ be non-CM elliptic curves over $\Q$ with the same
invariant $j\notin\{0,1728\}$. They satisfy
$\rho_E=\rho_{E'}$ and $I_E=I_{E'}$. The square class of
either Weierstrass discriminant in $\Q^\times/(\Q^\times)^2$
is the class of $j-1728$.
\end{lemma}
\begin{proof}
The two curves are quadratic twists. Indeed, in short equations
with coefficients $(a,b)$ and $(a',b')$, equality of the invariants
gives $(a'/a)^3=(b'/b)^2$. The coefficients are nonzero by the
restriction on $j$. Thus $(a',b')=(t^2a,t^3b)$ for
$t=(b'/b)/(a'/a)$. The isomorphism over $\Q(\sqrt t)$ multiplies
the coordinates by $t$ and $t\sqrt t$, respectively. Galois acts
on it through the sign of its action on $\sqrt t$.

Write $D$ for the fundamental discriminant of $\Q(\sqrt t)$, with
$D=1$ for the trivial extension. The Weil pairing identifies the
twisting sign with $\chi_D$ evaluated on the determinant. It follows
that in compatible bases the image of $E'$ is the image of $\Gamma_E$
under the map
\[
 T_D\colon\Grp\longrightarrow\Grp,\qquad T_D(g)=\chi_D(\det g)\,g .
\]
This continuous homomorphism preserves the determinant, so
$T_D^2$ is the identity. It preserves indices and carries Haar
probability on $\Gamma_E$ to Haar probability on $\Gamma_{E'}$.
Since $D_\Grp(T_D(g))=D_\Grp(g)$, the laws agree as well.
Finally, in a short model $Y^2=X^3+aX+b$ the Weierstrass invariants are $c_4=-48a$ and $c_6=-864b$. They satisfy
$c_4^3-c_6^2=1728\Delta_E$ and $c_4^3=j\Delta_E$, whence
\begin{equation}\label{eq:c6}
 c_6^2=(j-1728)\Delta_E.
\end{equation}
Both factors on the right are nonzero, which proves the assertion
about square classes.
\end{proof}

\begin{lemma}[Integral specializations]\label{lem:adelicspecialization}
For every $\eps>0$,
\[
 \#\{j\in\JJ:I_{E_j}\ne2\}\ll_\eps J^{1/2+\eps}.
\]
For every $j\in\JJ$ we have
$I_{E_j}\ll (1+\log J)^\gamma$ for an absolute constant $\gamma$.
\end{lemma}
\begin{proof}
Let $t$ be an indeterminate and consider over $\Q(t)$ the elliptic curve
\begin{equation}\label{eq:zyw}
 Y^2+XY=X^3-\frac{36}{t-1728}X-\frac1{t-1728}.
\end{equation}
Its invariants are $c_4=t/(t-1728)$ and
$\Delta=t^2/(t-1728)^3$. Thus the $j$-invariant is $t$ and the
specializations away from $0,1728$ are smooth. In this family
Zywina \cite[Example~1.18]{Zspec} gives the generic image $\Grp$
and the index $[\SL_2(\widehat\Z):[\Grp,\Grp]]=2$, where
$[\Grp,\Grp]$ is the closed commutator subgroup. The integral
estimate in \cite[Theorem~1.15]{Zspec}, over $\Q$ in one variable
with bound $|t|\le J$, counts the smooth specializations with index
equal to this commutator index. Their proportion among all
$2\lfloor J\rfloor+1$ integers is $1+O_\eps(J^{-1/2+\eps})$.
Restricting the exceptional set to $\JJ$ and applying
Lemma~\ref{lem:adelictwist} at $t=j$ proves the first assertion.
For the second, Zywina's unconditional bound
\cite[Theorem~1.1(i)]{Zindex} gives
$I_{E_j}\ll\max\{1,h(j)\}^{\gamma}$, where the logarithmic height
of an integer is $h(j)=\log\max\{1,|j|\}\le\log J$.
\end{proof}

\begin{proposition}[Mean and root mean square discrepancy]\label{prop:meanadelic}
For $0\le\theta<1$ and each $\eps>0$,
\begin{align}
 \avej\Da_\theta(\rho_j,\rgl)&\ll_{\theta,\eps}J^{-1/2+\eps},
 \label{eq:meanrho}\\
 \ms{\Da_\theta(\rho_j,\rgl)}&\ll_{\theta,\eps}J^{-1/4+\eps}.
 \label{eq:rmsrho}
\end{align}
\end{proposition}
\begin{proof}
Write $j-1728=\pm a n^2$ with $a\ge1$ squarefree and $n\ge1$.
By \eqref{eq:c6} the odd prime divisors of $\disc_{E_j}$ are
precisely those of $a$. For each $a$ there are at most
$2\sqrt{(J+1728)/a}$ parameters. On the index-two curves
Proposition~\ref{prop:serrediscrepancy} therefore gives
\[
 \sum_{\substack{j\in\JJ\\I_{E_j}=2}}\Da_\theta(\rho_j,\rgl)
 \ll_\theta\sqrt J
 \sum_{\substack{a\ge1\\a\ {\rm squarefree}}}
    a^{-1/2}\prod_{\substack{\ell\mid a\\\ell>2}}
                       C_\theta\ell^{\theta-3}
 \ll_\theta\sqrt J .
\]
The series has Euler product
$(1+2^{-1/2})\prod_{\ell>2}(1+C_\theta\ell^{\theta-7/2})$,
which converges for $\theta<1$. For every $j\in\JJ$,
Proposition~\ref{prop:individual} gives
\[
 \Da_\theta(\rho_j,\rgl)
 \le (I_{E_j}+1)\sum_{d\ge1}d^\theta\rgl(d)\ll_\theta I_{E_j}.
\]
In particular, the sum of squared discrepancies on the index-two
curves is also $O_\theta(\sqrt J)$. On the remaining curves we
apply both estimates of Lemma~\ref{lem:adelicspecialization}.
For $q=1,2$ and any $\eps>0$ this gives
\[
 \avej\Da_\theta(\rho_j,\rgl)^q
 \ll_{\theta,\eps}\frac{\sqrt J+
      J^{1/2+\eps/2}(1+\log J)^{q\gamma}}{|\JJ|}
 \ll_{\theta,\eps}J^{-1/2+\eps}.
\]
Here $|\JJ|\asymp J$, and a fixed power of $1+\log J$ is
$O_\eps(J^{\eps/2})$. Taking $q$th roots proves the proposition.
\end{proof}

\subsection{The lower bound}\label{subsec:adeliclower}
To obtain a lower bound for the mean, it suffices to find
$\gg\sqrt J$ parameters with discrepancy bounded away from zero.
The trace modulo four detects such a subfamily.

\begin{proposition}[The square-discriminant subfamily]\label{prop:squaredisc}
If $j\in\JJ$ has the form $1728+n^2$ with $n\ge1$, then
$\TV(\rho_j,\rgl)\ge1/6$. For all sufficiently large $J$ there
are $\gg\sqrt J$ such parameters.
\end{proposition}
\begin{proof}
The Weierstrass discriminant is a square by \eqref{eq:c6}.
By Lemma~\ref{lem:serrecharacter} the mod-two image lies in
the alternating subgroup of $G_2\simeq S_3$. Denote the order
of the mod-two image by $m$, so $m\in\{1,3\}$.
Only the identity in that subgroup has trace zero modulo two.
Indeed the other two elements of the alternating group have
order three, hence characteristic polynomial $T^2+T+1$ over $\F_2$.
The determinant modulo four is onto $(\Z/4\Z)^\times$ by the
Weil pairing. The joint projection to the mod-two image and the
determinant modulo four is surjective, since its order is divisible
by both $m$ and $2$, which are coprime, and is at most $2m$.
Consequently each of the $2m$ pairs has probability $1/(2m)$.

For $g\equiv I\bmod2$, writing $g=I+2H$ gives
$\tr g=2+2\tr H$ and $\det g\equiv1+2\tr H\bmod4$.
Thus $4\mid\tr g$ is equivalent to $\det g\equiv3\bmod4$
in this fiber. The other fibers all have odd trace. Therefore
\[
 V_{\rho_j}(2)=\frac1{2m}\in\{1/2,1/6\},\qquad
 V_{\rgl}(2)=\frac13.
\]
Here the full-group value follows from \eqref{eq:v}.
Taking the event $\{2,4,6,\ldots\}$ in total variation gives
$\TV(\rho_j,\rgl)\ge|1/(2m)-1/3|=1/6$ in either case.
The positive integers $n\le\sqrt{J-1728}$ give distinct
parameters, and excluding the finitely many CM invariants leaves
$\lfloor\sqrt{J-1728}\rfloor-O(1)$ of them.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:C}]
Proposition~\ref{prop:serrediscrepancy} proves \eqref{eq:exactTV}.
Since both adelic laws have mass zero at $0$, their total variation
equals half their $\Da_0$ discrepancy. Equation~\eqref{eq:meanrho}
with $\theta=0$ gives the upper bound in \eqref{eq:adelicmain}.
Proposition~\ref{prop:squaredisc} gives the lower bound on division
by $|\JJ|\asymp J$. The same subfamily gives lower bounds
$\gg J^{-1/2}$ and $\gg J^{-1/4}$ for the left sides of
\eqref{eq:meanrho} and \eqref{eq:rmsrho}, respectively, since
each discrepancy on this subfamily is at least $\Da_0\ge1/3$.
\end{proof}

\begin{proof}[Completion of Theorems~\ref{thm:A} and~\ref{thm:B}]
Section~\ref{sec:transfer} proves the empirical estimates with target
$\rgl$. For the other target insert $\rgl$ in the triangle inequality
for $\TV$ or $\Da_\theta$, then take the appropriate family norm.
With $\eps=1/8$, \eqref{eq:meanrho} and \eqref{eq:rmsrho} bound the
additional term by $O_\theta(J^{-3/8})$ in mean and by
$O_\theta(J^{-1/8})$ in root mean square. Since $J\ge x$, either
error is $O_{A,\theta}((\log x)^{-A})$ for each fixed $A>0$.
For $\lvert F\rvert\le1$ we have
$|\testlaw{\rho_j}{F}-\testlaw{\rgl}{F}|\le2\TV(\rho_j,\rgl)$,
uniformly in the common test $F$, so the same argument yields
\eqref{eq:testmain}. Taking $F=\one_{\{1\}}$ gives
\eqref{eq:ADHT}. Proposition~\ref{prop:individual} proves the
divergence assertion of Theorem~\ref{thm:B}.
\end{proof}

We now apply these estimates to conditioned empirical laws, moments
and varying prime cutoffs.
\section{Consequences and limitations}\label{sec:consequences}

The comparison with the individual adelic law in \sref{sec:adelic}
completes the family estimates. We use them in \sref{subsec:conditioning}
to condition the sample and compute its moments. Two cutoffs occur in
the squarefree problem. The prime bound $x$ in \sref{subsec:primecutoff}
determines which Frobenius traces are sampled. The sieve bound $y$ in
\sref{subsec:sievecutoff} determines which prime squares are tested in
each trace. Varying $y$ at a prescribed invariant leads to the
pointwise criterion in \sref{subsec:prescribed}.

\subsection{Conditioning and moments}\label{subsec:conditioning}
Let $P^+_{j,x}$ be the empirical law conditional on good reduction
and nonzero trace. If the conditioning event is empty, take any
probability law on $\N$. In both cases extend $P^+_{j,x}$ by zero
at $0$. For $\theta>0$ write
\[
 m_\theta(j,x)=\sum_{d\ge1}d^\theta P_{j,x}(d)
\]
for the moment with respect to the original sample.

\begin{corollary}[The conditioned law and the moment threshold]\label{cor:moments}
Estimates \eqref{eq:tvmain} and \eqref{eq:testmain} hold with
$P^+_{j,x}$ in place of
$P_{j,x}$ for either target in Theorem~\ref{thm:A}.
Suppose $x\to\infty$ and $J/x\to\infty$. For $0<\theta<1$,
$m_\theta(j,x)$ converges in $L^1$ over $\JJ$ to
\[
 M_\theta=\prod_\ell\left(b_\ell+
                       \frac1{\ell^{2-\theta}-1}\right).
\]
The convergence also holds in mean square for $0<\theta<1/2$.
For every fixed $\theta\ge1$, $m_\theta(j,x)$ tends to infinity
in probability over $\JJ$.
\end{corollary}
\begin{proof}
Put $u=P_{j,x}(0)$. On $\N$ one has
$P_{j,x}(d)=(1-u)P^+_{j,x}(d)$, including when $u=1$.
The differences at zero and on $\N$ each contribute $u$ to the
sum of absolute differences. Thus $\TV(P^+_{j,x},P_{j,x})=u$.
Testing $\{0\}$ gives $u\le\TV(P_{j,x},\lambda_j)$ because
$\lambda_j(0)=0$. The triangle inequality gives \eqref{eq:tvmain}
for the conditioned law. For \eqref{eq:testmain}, its left-hand
side increases by at most $2\ms{u}$ on conditioning, since
$|\langle P^+_{j,x}-P_{j,x},F\rangle|\le2u$ for $|F|\le1$.
The common test $\one_{\{0\}}$ in \eqref{eq:testmain} bounds
$\ms{u}\ll_A\ps+(\log x)^{-A}$.

For $0<\theta<1$, Lemma~\ref{lem:gl} gives probabilities
$b_\ell$ at local exponent zero and $\ell^{-2k}$ at exponent
$k\ge1$. The local moment is therefore
$b_\ell+\sum_{k\ge1}\ell^{k(\theta-2)}$.
By independence, the product of these moments over $\ell\le y$
is the expectation of the corresponding partial product of prime
powers. The latter random variable increases to $D_\Grp^\theta$.
Monotone convergence gives
$M_\theta=\sum_{d\ge1}d^\theta\rgl(d)<\infty$,
where finiteness follows from Proposition~\ref{prop:individual}.
Since $|m_\theta(j,x)-M_\theta|\le\Da_\theta(P_{j,x},\rgl)$,
both norm limits follow from Theorem~\ref{thm:B}.

Now fix $\theta\ge1$ and $T>0$. By
Proposition~\ref{prop:individual} there is an integer $R$ with
$\sum_{d\le R}d^\theta\rgl(d)>2T$, where the sum starts at $1$.
Apply \eqref{eq:testmain} to the common test equal to
$(d/R)^\theta$ for $1\le d\le R$ and zero elsewhere. Multiplication
by $R^\theta$ gives convergence in mean square of the truncated
empirical moment to this finite sum. If $m_\theta(j,x)\le T$, the
truncated moment differs from the sum by more than $T$. Chebyshev's
inequality makes the proportion of such $j$ tend to zero.
\end{proof}

\subsection{Choosing the prime cutoff after the curve}\label{subsec:primecutoff}
Theorem~\ref{thm:A} controls the exceptional proportion for each
$x$. To obtain one exceptional set for an entire interval, we
discretize the interval by prime counts.

\begin{corollary}[Simultaneous prime cutoffs]\label{cor:maximal}
For $3\le X\le Y\le J$ put
$W_Y=\ps(Y,J)\log(e/\ps(Y,J))$, with $\ps$ as in \eqref{eq:scale}.
For either target in Theorem~\ref{thm:A} and every fixed $A>0$,
uniformly in $X,Y,J$,
\begin{equation}\label{eq:maximal}
 \left\|\sup_{X\le x\le Y}
      \TV(P_{j,x},\lambda_j)\right\|_{2,\mathcal J}
 \ll_A W_Y^{2/3}+(\log X)^{-A}.
\end{equation}
Consequently, if $X\to\infty$ and $J/Y\to\infty$, then for each
fixed $\eta>0$,
\begin{equation}\label{eq:uniformratio}
 \frac1{|\JJ|}\#\left\{j\in\JJ:
 \sup_{X\le x\le Y}
 \left|\frac{\pi^{\rm sf}_{E_j}(x)}{\delta_{E_j}\pi(x)}-1\right|>\eta
 \right\}\longrightarrow0 .
\end{equation}
\end{corollary}
\begin{proof}
\step{1}{Discretization by prime counts}
Put $h=W_Y^{2/3}+(\log X)^{-A}$. Since total variation is at most
one, \eqref{eq:maximal} is immediate for $h\ge1/2$. Suppose
$h<1/2$. Starting from $n_0=\pi(X)$, form
$n_{i+1}=\lceil(1+h)n_i\rceil$, retaining the terms at most
$\pi(Y)$. Set $x_0=X$ and, for $i\ge1$, let $x_i$ be the $n_i$th
prime. Given $x\in[X,Y]$, choose the last $n_i\le\pi(x)$. Then
$n_i\le\pi(x)<(1+h)n_i$ since $\pi(x)$ is an integer smaller
than $\lceil(1+h)n_i\rceil$, including in the last interval.
Of the $\pi(x)$ observations, the first $n_i$ have law $P_{j,x_i}$,
and all later observations together have weight $1-n_i/\pi(x)<h$.
Hence $\TV(P_{j,x},P_{j,x_i})\le h$ for every $j$.

\step{2}{Summation over the grid}
Every interval in either dyadic partition
$(2^{-r-1}Y,2^{-r}Y]$ or $[2^rX,2^{r+1}X)$, $r\ge0$, contains
$O(1/h)$ grid points. In fact, if $u,v$ are its first and last
points and it contains $m$ points, then
$(1+h)^{m-1}\le\pi(v)/\pi(u)\le\pi(2u)/\pi(u)\ll1$
by the prime number theorem. Use $\log(1+h)\ge h/2$.

For $X\le z\le Y$ define $W_z=\ps(z,J)\log(e/\ps(z,J))$ and
write $a=\log(Y/z)$. The inequality
$1+\log(J/z)\le(1+\log(J/Y))(1+a)$ gives
$\lgl(J/z)\le\lgl(J/Y)+\log(1+a)$. Since $\lgl$ is increasing
and $\lgl(J/Y)\ge1$, the ratio $s=\ps(z,J)/\ps(Y,J)$ satisfies
\[
 e^{-a}\le s^2\le e^{-a}(1+a)\le1.
\]
Thus $\log(1/s)\le a/2$. As $\ps(Y,J)\le1$,
\[
 \frac{W_z}{W_Y}
  =s\left(1+\frac{\log(1/s)}{\log(e/\ps(Y,J))}\right)
  \le s(1+a/2).
\]
In the dyadic intervals measured from $Y$ this gives
$W_z^2\ll 2^{-r}(1+r)^3W_Y^2$.

By Step~1 the supremum in \eqref{eq:maximal} is at most $h$ plus
the maximum at the grid points. Bound the square of the maximum
by the sum of squares and apply \eqref{eq:tvmain} with $B=2A+2$
in place of $A$. Sum $W_{x_i}^2$ in the intervals measured from
$Y$ and the logarithmic errors in those measured from $X$. This gives
\[
 \left\|\sup_{X\le x\le Y}\TV(P_{j,x},\lambda_j)\right\|_{2,\mathcal J}^2
 \ll_A h^2+\frac{W_Y^2}{h}\sum_{r\ge0}2^{-r}(1+r)^3
       +\frac1h\sum_{r\ge0}(\log X+r\log2)^{-2B}.
\]
The first series converges and $W_Y^2\le h^3$. By integral
comparison the second is $O_A((\log X)^{1-2B})=O_A(h^3)$,
since $2B-1>3A$. This proves \eqref{eq:maximal}.

\step{3}{Passage to the relative squarefree count}
Proposition~\ref{prop:individual} gives $\delta_{E_j}>0$.
Testing $\{1\}$ gives
$|\delta_{E_j}-\delta_{\rm gl}|\le\TV(\rho_j,\rgl)$, so
Theorem~\ref{thm:C} and Markov's inequality bound the proportion
with $\delta_{E_j}<\delta_{\rm gl}/2$ by $O_\eps(J^{-1/2+\eps})$.
For all other $j$, testing $\{1\}$ against $P_{j,x}-\rho_j$
bounds the supremum in \eqref{eq:uniformratio} by $2/\delta_{\rm gl}$ times
$\sup_{X\le x\le Y}\TV(P_{j,x},\rho_j)$. Chebyshev's inequality
and \eqref{eq:maximal} give an additional exceptional proportion
$O_{A,\eta}(h^2)$. Taking, for example, $\eps=1/4$, both bounds
tend to zero in the stated regime.
\end{proof}

\subsection{Prime squares missed by a finite sieve}\label{subsec:sievecutoff}
We now fix the prime sample $p\le x$ and vary the sieve cutoff.
For $2\le y\le Z\le\infty$ with $y$ finite, let $U_{j,x}(y,Z)$
be the number of good primes $p\le x$ with $a_p(E_j)\ne0$ and
$\ell^2\mid a_p(E_j)$ for some prime $y<\ell\le Z$, divided by
$\pi(x)$. Define $T_{j,x}(y,Z)$ by requiring in addition
$q^2\nmid a_p(E_j)$ for every prime $q\le y$. Thus $T_{j,x}(y,\infty)$
is the excess of the proportion passing the finite sieve over the
squarefree proportion.

\begin{corollary}[Large prime squares in the family]\label{cor:familytail}
Put $B(y)=\prod_{\ell\le y}b_\ell$ and
$C(y,Z)=1-\prod_{y<\ell\le Z}b_\ell$, using the local
probabilities of Lemma~\ref{lem:gl}. For every $A>0$, uniformly
in $J\ge x\ge3$ and in the cutoffs $2\le y\le Z\le\infty$ common
to all curves, with $y$ finite,
\begin{align}
 \ms{U_{j,x}(y,Z)-C(y,Z)}
 &+\ms{T_{j,x}(y,Z)-B(y)C(y,Z)}
 \nonumber\\[-3pt]
 &\ll_A \ps+(\log x)^{-A}.\label{eq:familytail}
\end{align}
For every common lower bound $2\le y_0<\infty$ one also has
\begin{equation}\label{eq:familytailmax}
 \ms{\sup_{\substack{y_0\le y\le Z\le\infty\\ y<\infty}} T_{j,x}(y,Z)}
 \le \ms{U_{j,x}(y_0,\infty)}
 \ll_A \frac1{y_0\log y_0}+\ps+(\log x)^{-A}.
\end{equation}
Both norms in \eqref{eq:familytailmax} tend to zero whenever
$x,y_0,J/x\to\infty$.
\end{corollary}
\begin{proof}
For $d\ge1$ let the first test be the indicator that some
prime in $(y,Z]$ divides $d$. For the second test also
require that no prime $q\le y$ divide $d$. Set both tests
equal to zero at $d=0$. Since $\ell\mid D(t)$ is equivalent to
$\ell^2\mid t$ for $t\ne0$, their empirical means are
$U_{j,x}(y,Z)$ and $T_{j,x}(y,Z)$, respectively. Under $\rgl$
the events $\ell\mid d$ are independent, with probabilities
$1-b_\ell$ by \eqref{eq:tailgl}. The two means under $\rgl$ are
therefore $C(y,Z)$ and $B(y)C(y,Z)$, also for $Z=\infty$ by
continuity from below. Equation~\eqref{eq:testmain} applies to
each common test and gives \eqref{eq:familytail}.

For each $j$ and $y\ge y_0$, every prime counted by $T_{j,x}(y,Z)$
also contributes to $T_{j,x}(y_0,\infty)$. The latter occurs at the
admissible pair $(y_0,\infty)$, so it equals the supremum in
\eqref{eq:familytailmax} and is bounded by $U_{j,x}(y_0,\infty)$.
The union bound and $\pi(t)\ll t/\log t$ give
\[
 C(y_0,\infty)\le \sum_{\ell>y_0}\frac1{\ell^2-1}
 \ll \sum_{k\ge0}\frac{\pi(2^{k+1}y_0)}{(2^ky_0)^2}
 \ll\frac1{y_0\log y_0}.
\]
Apply \eqref{eq:familytail} at the common pair $(y_0,\infty)$ and
use the triangle inequality.
\end{proof}

For example, $y_0=\sqrt{\log x/\log\log x}$ gives
$1/(y_0\log y_0)\ll(\log x\log\log x)^{-1/2}$ for large $x$.
In \eqref{eq:familytailmax} the sieve cutoffs may be chosen
separately on each curve, subject only to the common lower bound.

\subsection{Quadratic twists and the prescribed-curve question}\label{subsec:prescribed}
Lemma~\ref{lem:adelictwist} shows that quadratic twisting preserves
the adelic law. For the empirical law the primes ramified in the
twisting character also enter. If $\chi$ is a quadratic character
of $\operatorname{Gal}(\overline{\Q}/\Q)$, write $P^\chi_{j,x}$ for
the empirical law of the twist of $E_j$ by $\chi$. Fix a prime above
$p$ and let $I_p$ be its inertia subgroup, consisting of the elements
that stabilize this prime and act trivially on its residue field.
Call $p$ ramified in $\chi$ when $\chi$ is nontrivial on $I_p$, and
let $r_\chi(x)$ count such primes up to $x$.

\begin{proposition}[The empirical law of a quadratic twist]\label{prop:empiricaltwist}
For every $j\in\JJ$, every quadratic character $\chi$ and $x\ge3$,
\[
 \TV(P^\chi_{j,x},P_{j,x})\le r_\chi(x)/\pi(x).
\]
For twists varying with $j$,
$\ms{\TV(P^{\chi_j}_{j,x},P_{j,x})}\le\ms{r_{\chi_j}(x)/\pi(x)}$.
\end{proposition}
\begin{proof}
Suppose $p$ is unramified in $\chi$, and choose a prime $\ell\ne p$.
The $\ell$-adic Tate module of $E_j$ is the inverse limit of its
groups $E_j[\ell^n]$ under multiplication by $\ell$. Twisting
multiplies the Galois action on this module by $\chi$, as in the
proof of Lemma~\ref{lem:adelictwist}. Thus the two inertia actions
agree. The criterion of N\'eron--Ogg--Shafarevich
\cite[Chap.~VII, Theorem~7.1]{Sil} identifies good reduction at $p$
with trivial inertia action. Both curves therefore have the same
reduction status at $p$. In the good case their traces differ by
the sign of $\chi$ on Frobenius, so their recorded values agree,
including for trace zero. In the bad case both record zero. Sampling
the same prime on both curves gives equal observations outside a set
of probability $r_\chi(x)/\pi(x)$. This bounds the difference of the
probabilities of every event. Taking the family norm gives the last
assertion.
\end{proof}

For fixed $\chi$, only the finitely many primes ramified in the field
fixed by $\ker\chi$ can contribute, so $r_\chi(x)=O_\chi(1)$.
The length condition
$J/x\to\infty$ has a separate source in the analytic argument.
To examine it, let $Z_f$ and $W_f$ denote the quantities $Z$ and $W$
in Lemma~\ref{lem:transfer} for $f=(f_p)_{p\le x}$, and recall
$K=2\lfloor J\rfloor+1$.

\begin{proposition}[Optimality of the transfer inequality]\label{prop:optimaltransfer}
For $J\ge x\ge3$ the exact coefficient in \eqref{eq:dual} is
\[
 \sup_{f:\, W_f>0}\frac{\|Z_f\|_{2,J}^2}{W_f}
 = \frac{\Delta(K,x)}{K\pi(x)}.
\]
The supremum runs over all functions $f_p:\F_p\to\C$. For each
fixed $C\ge1$ this coefficient is $\asymp_C 1$ uniformly for
$x\le J\le Cx$ as $x\to\infty$.
\end{proposition}
\begin{proof}
Equation~\eqref{eq:dual} gives the upper bound. For the reverse
inequality, choose any nonzero coefficient vector $b=(b_{p,a})$
indexed by $p\le x$ and $1\le a<p$. Fourier inversion gives
functions of mean zero with $\widehat f_p(a)=b_{p,a}$, so Parseval
gives $\pi(x)W_f=\sum_{p,a}|b_{p,a}|^2$. On the integers
$|j|\le J$ the vector $(\pi(x)Z_f(j))_j$ is the transpose of the
large sieve matrix in \eqref{eq:primeLS} applied to $b$, after
multiplying each coordinate of $b$ by the translation phase in
the proof of Lemma~\ref{lem:transfer}. The phases preserve the
Euclidean norm, and the transpose has the same operator norm as
the original matrix. Maximizing over $b$ gives the stated equality
by the definition of $\Delta(K,x)$. When $x\le J\le Cx$, we have
$x\le K\le(2C+1)x\le x^{3/2}$ for sufficiently large $x$.
Theorem~\ref{thm:D} with $\eps=1/2$ and the prime number theorem
give $\Delta(K,x)/(K\pi(x))\asymp (x/K)\lgl(K/x)\asymp_C 1$.
\end{proof}

Proposition~\ref{prop:optimaltransfer} leaves open whether the
particular functions defined by Frobenius traces give decay at
$J\asymp x$.

For a prescribed non-CM integral invariant $j_0$, let
$e_j(x)=P_{j,x}(1)-\delta_{E_j}$. Retaining the term $j_0$ in the
family mean gives $|e_{j_0}(x)|\le |\JJ|^{1/2}\ms{e_j(x)}$
as soon as $J\ge|j_0|$. The contribution of $\ps$ from
\eqref{eq:ADHT} to this bound has order $\sqrt{x\lgl(J/x)}$.
An error of fixed size at a single index contributes only
$O(|\JJ|^{-1/2})$ to the norm, even if that index is exceptional
at every cutoff in \eqref{eq:maximal}. For one curve, the term
$T_{j_0,x}(y,\infty)$ in \sref{subsec:sievecutoff} gives the
following exact criterion.

\begin{proposition}[Finite sieves for a prescribed curve]\label{prop:fixedsieve}
For each fixed non-CM integral invariant $j_0$, the asymptotic
$P_{j_0,x}(1)\to\delta_{E_{j_0}}$ as $x\to\infty$ holds if and
only if
\[
 \lim_{y\to\infty}\limsup_{x\to\infty} T_{j_0,x}(y,\infty)=0.
\]
\end{proposition}
\begin{proof}
Write $E=E_{j_0}$ and let $\Q(E[m])$ denote the field generated by the coordinates of its $m$-torsion points. For finite $y\ge2$ put
$m_y=\prod_{q\le y}q^2$, the product being over primes. Let
$\delta_E(y)$ be the Haar probability on $\Gamma_E$ that
$q^2\nmid\tr g_q$ for every $q\le y$. The condition is determined
modulo $m_y$ and is invariant under conjugation. At good primes
$p\nmid m_y$, the trace of Frobenius on $E[m_y]$ is congruent
to $a_p(E)$ modulo $m_y$. Since $2\le y$, a zero trace cannot
pass the finite sieve. Chebotarev's density theorem \cite{SerreCheb}
for the finite Galois extension $\Q(E[m_y])/\Q$ therefore gives
\[
 P_{j_0,x}(1)+T_{j_0,x}(y,\infty)\longrightarrow\delta_E(y)
 \qquad (x\to\infty,\ y\text{ fixed}).
\]
The finitely many primes of bad reduction or dividing $m_y$ do not
affect this limit. The Haar events decrease to the squarefree
event, so $\delta_E(y)\downarrow\delta_E$ by continuity from above.
Consequently $\limsup_x P_{j_0,x}(1)\le\delta_E$, and for every
fixed $y$,
\[
 \limsup_{x\to\infty}T_{j_0,x}(y,\infty)
   =\delta_E(y)-\liminf_{x\to\infty}P_{j_0,x}(1).
\]
Letting $y\to\infty$ gives the equivalence.
\end{proof}


\begin{thebibliography}{99}

\bibitem{ADHT} S. Akhtari, C. David, H. Hahn and L. Thompson.
\emph{Distribution of squarefree values of sequences associated with elliptic curves}.
Contemp. Math. \textbf{606} (2013), 171--188.
\arxiv{1210.3433}. \doi{10.1090/conm/606/12146}.

\bibitem{BCM} A. Barquero-S\'anchez and J. Calvo-Monge.
\emph{The density and distribution of CM elliptic curves over $\Q$}.
J. Math. Anal. Appl. (2025), article 129192.
\arxiv{2411.13526}. \doi{10.1016/j.jmaa.2024.129192}.

\bibitem{Wolke} D. Wolke.
\emph{Farey fractions with prime denominator and the large sieve}.
M\'em. Soc. Math. France \textbf{25} (1971), 183--188.
\doi{10.24033/msmf.52}.

\bibitem{Wolke2} D. Wolke.
\emph{On the large sieve with primes}.
Acta Math. Acad. Sci. Hungar. \textbf{22} (1971/72), 239--247.

\bibitem{Iwa} H. Iwaniec.
\emph{The large sieve with prime moduli}.
Rev. Mat. Iberoam. \textbf{38} (2022), 2337--2354.
\doi{10.4171/RMI/1381}.

\bibitem{CH} W. Castryck and H. Hubrechts.
\emph{The distribution of the number of points modulo an integer on
elliptic curves over finite fields}.
Ramanujan J. \textbf{30} (2013), 223--242.
\arxiv{0902.4332}. \doi{10.1007/s11139-012-9444-0}.

\bibitem{Jones} N. Jones.
\emph{Almost all elliptic curves are Serre curves}.
Trans. Amer. Math. Soc. \textbf{362} (2010), 1547--1570.
\arxiv{math/0611096}.

\bibitem{JonesAvg} N. Jones.
\emph{Averages of elliptic curve constants}.
Math. Ann. \textbf{345} (2009), 685--710.
\doi{10.1007/s00208-009-0373-1}.

\bibitem{Zspec} D. Zywina.
\emph{Hilbert's irreducibility theorem and the larger sieve}.
Preprint, 2010. \arxiv{1011.6465}.

\bibitem{Brau} J. Brau.
\emph{Character sums for elliptic curve densities}. Preprint, 2017.
\arxiv{1703.04154}.

\bibitem{Serre} J.-P. Serre.
\emph{Propri\'et\'es galoisiennes des points d'ordre fini des
courbes elliptiques}. Invent. Math. \textbf{15} (1972), 259--331.
\doi{10.1007/BF01405086}.

\bibitem{SerreCheb} J.-P. Serre.
\emph{Quelques applications du th\'eor\`eme de densit\'e de Chebotarev}.
Publ. Math. Inst. Hautes \'Etudes Sci. \textbf{54} (1981), 123--201.
\doi{10.1007/BF02698692}.

\bibitem{Sil} J. H. Silverman.
\emph{The Arithmetic of Elliptic Curves}. Second edition.
Graduate Texts in Mathematics \textbf{106}, Springer, Dordrecht, 2009.
\doi{10.1007/978-0-387-09494-6}.

\bibitem{ADJ} A. Akbary, C. David and R. Juricevic.
\emph{Average distributions and products of special values of $L$-series}.
Acta Arith. \textbf{111} (2004), 239--268.
\doi{10.4064/aa111-3-3}.

\bibitem{MVbook} H. L. Montgomery and R. C. Vaughan.
\emph{Multiplicative Number Theory I. Classical Theory}.
Cambridge Studies in Advanced Mathematics \textbf{97},
Cambridge University Press, Cambridge, 2007.
\doi{10.1017/CBO9780511618314}.

\bibitem{MV} H. L. Montgomery and R. C. Vaughan.
\emph{The large sieve}.
Mathematika \textbf{20} (1973), 119--134.
\doi{10.1112/S0025579300004708}.

\bibitem{Zindex} D. Zywina.
\emph{Bounds for Serre's open image theorem}.
Preprint, 2011. \arxiv{1102.4656}.
\end{thebibliography}
\end{document}